\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.25in,textheight=9in,centering,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage{microtype,booktabs,enumitem}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{22,65,99}
\usepackage[colorlinks=true,allcolors=linkblue,bookmarksnumbered=true,
  pdftitle={Undecidability of strict stability for two positive rational matrices},
  pdfauthor={Jun Liu}]{hyperref}
\usepackage{bookmark}

\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\jsr}{\widehat\rho}
\newcommand{\eps}{\varepsilon}
\newcommand{\cA}{\mathcal A}
\newcommand{\cD}{\mathcal D}
\newcommand{\code}{\operatorname{code}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\leanrepo}{https://github.com/j49liu/strict-jsr-undecidability-lean}
\newcommand{\leancommit}{9ae8606b52c714f5127a13e0a8e2dec7e40bd83a}
\newcommand{\leanfile}[2]{\href{\leanrepo/blob/\leancommit/#1}{#2}}
\newcommand{\leanthm}[3]{\leanfile{StrictStability/#1.lean\#L#2}{\texttt{#3}}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\setlist{topsep=4pt,itemsep=3pt,parsep=0pt}
\setlist[enumerate]{leftmargin=2em}
\setlist[itemize]{leftmargin=1.5em}
\allowdisplaybreaks[2]
\title{\bfseries Undecidability of strict stability\\
for two positive rational matrices}
\author{Jun Liu}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
For every sufficiently large \(d\), it is undecidable whether two
strictly positive rational matrices of order \(d\) have joint spectral
radius less than one. This holds even when all products are uniformly
bounded and every periodic switching signal gives exponential decay.
We fix one matrix and let the other depend affinely on a single
dyadic parameter. Deciding strict stability from this parameter is
complete for computably enumerable problems.

We prescribe the same row sums and the same column sums for both
matrices. In each list, one sum exceeds one, another falls short
by the same amount and the rest equal one. When the four exceptional
indices are distinct, undecidability persists arbitrarily close to
the matrix with every entry equal to \(1/d\). If an exceptional row
and column share an index and all entries are within relative error
\(1/16\) of \(1/d\), strict stability holds exactly when their sums
lie on opposite sides of one. The proof encodes a computation in
paperfolding sequences. We formalize the results in Lean~4.
\end{abstract}

\section{Introduction}\label{sec:intro}

Consider a linear system that switches between two matrices,
\[
                 x_{n+1}=A_{\sigma_n}x_n,\qquad \sigma_n\in\{0,1\}.
\]
One way to test stability is to choose a finite sequence of switches
and repeat it forever. Suppose that every such periodic signal
drives every initial state to zero exponentially fast. The decay
rate may depend on the period. Can we decide whether a single
exponential bound works for all switching signals?

We prove that this question is undecidable for two strictly
positive rational matrices in every sufficiently large dimension.
We can even fix one matrix and all the row and column sums of the
other. The only input is a rational number that specifies where the
second matrix lies on a fixed line segment.

\subsection{The stability test and its boundary}

Let \(\cA=\{A_1,\ldots,A_s\}\) be a nonempty family of real
\(d\times d\) matrices. For a word \(w=i_1\cdots i_n\), write
\(A_w=A_{i_1}\cdots A_{i_n}\), with the identity as the empty product.
We multiply in displayed order. Reversing all words of a given
length gives the same set of products as chronological multiplication
on column vectors. Let
\[
 M_n(\cA)=\max_{|w|=n}\|A_w\|_\infty,\qquad
 \jsr(\cA)=\lim_{n\to\infty}M_n(\cA)^{1/n}
           =\inf_{n\ge1}M_n(\cA)^{1/n},
\]
where \(\|\cdot\|_\infty\) is the maximum absolute row sum.
Submultiplicativity of \(M_n\) gives the limit and the infimum
formula. Equivalence of norms makes the \emph{joint spectral radius}
\(\jsr\), introduced by Rota and Strang~\cite{RS}, independent of
the choice of norm.

We call \(\cA\) \emph{strictly stable} if \(\jsr(\cA)<1\).
This holds exactly when there are \(K<\infty\) and \(0<r<1\) such
that \(\|A_w\|_\infty\le K r^{|w|}\) for every word \(w\).
Indeed, if \(M_n<1\), choose \(r<1\) with \(M_n<r^n\) and split
each word into blocks of length \(n\) and a remainder. One can take
\(K=\max_{0\le j<n}M_jr^{-j}\). Conversely, the exponential bound
gives \(M_n<1\) for all sufficiently large \(n\).

For a finite family, convergence of every trajectory to zero already
implies a uniform exponential bound. Indeed, convergence on the
coordinate vectors gives convergence in norm for each signal. Each signal thus starts with a
nonempty block of norm below \(1/2\). These prefixes define an open
cover of the compact space of signals. A finite subcover bounds the
required length by some \(N\). Applying this argument to successive
tails gives at least \(\lfloor n/N\rfloor\) complete blocks and a
remainder of length less than \(N\). Thus
\(M_n\le 2^{-\lfloor n/N\rfloor}\max_{0\le j<N}M_j\).

For rational matrices the infimum formula gives a finite
certificate of strict stability. Search for a length \(n\) at which \emph{every}
product has norm below one. There is also a finite certificate of
failure in many cases. Write \(\rho(B)\) for the spectral radius of
a matrix \(B\), and call \(B\) \emph{Schur} if \(\rho(B)<1\).
A single nonempty word \(w\) with \(\rho(A_w)\ge1\) rules out strict
stability, since the powers of \(A_w\) fail to tend to zero. Both
tests use exact arithmetic. In the second test one may, for instance,
compare the moduli of the algebraic roots of a characteristic
polynomial with one.

The Berger--Wang formula~\cite{BW} gives
\(\jsr(\cA)=\limsup_{n\to\infty}\max_{|w|=n}\rho(A_w)^{1/n}\).
Thus a search for the second certificate succeeds whenever
\(\jsr(\cA)>1\). Running the two searches in parallel leaves precisely
the case
\begin{equation}\label{eq:boundary}
 \jsr(\cA)=1,\qquad \rho(A_w)<1\quad\text{for every nonempty word }w.
\end{equation}
Here every periodic signal gives exponential decay at a rate that
may depend on the period. Indeed, the powers of the product over
one period decay exponentially and there are only finitely many
partial periods. Yet at each length some product has norm at least
one. We encode the failure of a program to halt in exactly this case.

\subsection{Main results}

We use binary encodings of integer numerators and positive denominators.
A problem is \emph{computably enumerable} if an algorithm accepts
exactly its yes instances and may run forever on other inputs. It is
\emph{complete} for this class if it is computably enumerable and
every problem in the class reduces to it by a computable many-one
map. Such a map produces one instance with the same answer. When
we impose a promise, the map meets the promise on both branches and
the recognition algorithm need only be correct on promised inputs.

We first encode a computation in a family whose size may depend
on the program. We then show how to encode the program in a single
parameter of one of two matrices.
\begin{theorem}\label{thm:main}
Given a deterministic Turing machine and its input, one can compute a
finite nonempty family \(\cA\) of nonnegative rational matrices such
that all products are uniformly bounded, every nonempty product is Schur,
and
\[
 \begin{cases}
 \jsr(\cA)<1 &\text{if the machine halts},\\
 \jsr(\cA)=1 &\text{if the machine runs forever}.
 \end{cases}
\]
Thus strict stability is complete for computably enumerable problems
even under these restrictions.
\end{theorem}

For the pair of matrices we can prescribe both the row sums and
the column sums. Write \(e_i\) for the \(i\)-th coordinate vector
and \(\mathbf1\) for the vector of ones. For distinct row
indices \(i,j\), distinct column indices \(k,\ell\) and \(\alpha>0\),
the prescribed sums are
\begin{equation}\label{eq:margins}
 A\mathbf1=\mathbf1+\alpha(e_i-e_j),\qquad
 A^\top\mathbf1=\mathbf1+\alpha(e_k-e_\ell).
\end{equation}
In each list only two sums differ from one. A dyadic rational is a
number of the form \(a/2^b\) with \(a\in\Z\) and \(b\ge0\) an integer.

\begin{theorem}\label{thm:line}
There exists a positive integer \(d_0\) such that for each integer
\(d\ge d_0\) and all rationals \(0<\eps<1\), \(0<\alpha\le\eps/16\),
there are three rational \(d\times d\) matrices \(X_0,X_1,X_2\) with the following
properties. Set
\[
                  \mathcal B(t)=\{X_0,(1-t)X_1+tX_2\}.
\]
\begin{enumerate}
\item For all real \(0\le t\le1\), both matrices have entries in
\(((1-\eps)/d,(1+\eps)/d)\) and satisfy \eqref{eq:margins} with
the same four pairwise distinct indices, independent of \(t\).
\item Throughout this interval every product has maximum absolute
row sum at most three, every nonempty product is Schur and
\(\jsr(\mathcal B(t))\le1\).
\item On positive dyadic inputs \(t\le1\), deciding whether
\(\jsr(\mathcal B(t))<1\) is complete for computably enumerable
problems.
\end{enumerate}
\end{theorem}

The matrices \(X_0,X_1,X_2\) may depend on \(d,\eps,\alpha\).
Only \(t\) is part of the input. A simultaneous permutation places
the four exceptional sums at any prescribed distinct indices.
Since we choose \(d\) before \(\eps\), both matrices can lie in any
prescribed neighborhood of the averaging matrix
\(J_d=\mathbf1\mathbf1^\top/d\) without increasing the dimension.
The proof uses a large dimension. The case of order two remains open.

\paragraph{When the prescribed sums decide stability.}
If an exceptional row and an exceptional column share an index,
the signs of their deviations from one determine the answer near
\(J_d\). No assumption on periodic products is needed.

\begin{proposition}\label{prop:overlap}
Let \(0<\alpha<1\). Suppose every generator satisfies
\eqref{eq:margins} with the same \(i,j,k,\ell,\alpha\), and
every entry differs from \(1/d\) by at most \(1/(16d)\).
If \(\{i,j\}\cap\{k,\ell\}\ne\varnothing\), the family is strictly
stable if and only if \(i=\ell\) or \(j=k\).
\end{proposition}

For example, fix \(d\ge d_0\) and a rational \(0<\alpha\le1/256\).
Consider rational pairs satisfying the entry bound in
Proposition~\ref{prop:overlap}. In both matrices, rows 1 and 2 sum to
\(1+\alpha\) and \(1-\alpha\), respectively, and column 3 sums to
\(1-\alpha\). All other sums equal one except for one column with
sum \(1+\alpha\). Only the location of this excess changes below.
\begin{center}
\begin{tabular}{cl}
\toprule
Column with sum \(1+\alpha\) & Strict stability \\
\midrule
2 & Every pair is strictly stable \\
1 & No pair is strictly stable \\
4 & Undecidable \\
\bottomrule
\end{tabular}
\end{center}
The first two cases follow from Proposition~\ref{prop:overlap}.
The third follows from Theorem~\ref{thm:line} with \(\eps=1/16\).
Section~\ref{sec:consequences} proves the sign test and shows that
on stable instances of the constructed line there is no computable
bound on the first contracting length in terms of the bit length of \(t\).

\subsection{Related work}\label{sec:related}

\paragraph{Stability under arbitrary switching.}
Blondel and Tsitsiklis~\cite[Open Problem~2]{BT99} asked for which
fixed dimensions and numbers of matrices stability is decidable.
Jungers~\cite[Section~2.2.3, Open Question~1]{Jungers} asked for one
algorithm for all finite families.
Blondel and Tsitsiklis~\cite[Theorem~2]{BT00} proved undecidability
of product boundedness and of the comparison \(\jsr\le1\), even for
rational pairs. Both questions have an affirmative answer throughout
the family in Theorem~\ref{thm:line}. The distinction between
\(\jsr<1\) and \(\jsr=1\) carries the computation.

Coincidentally, three preprints from December 2026 prove that strict
stability is undecidable. We describe them in order of appearance.

Chen~\cite[Theorem~1]{Chen} computes from a program a finite family of
nonnegative rational matrices. The joint spectral radius is less than
one if the program halts and equals one otherwise. Both the number
and the order of the matrices depend on the program. The construction
tensors copies of one rational pair along the edges of a finite graph.
The extremal sequences of the pair carry a hierarchy of residue classes
modulo powers of three, and the graph reads four levels of this
hierarchy at once to check a computation. Chen also shows that strict
stability is complete for computably enumerable problems and that no
computable function bounds the first contracting length on all stable
instances~\cite[Section~7]{Chen}.

Tanaka~\cite[Theorem~1.2 and Remark~1.5]{Tanaka} fixes the number of
rational matrices and keeps all products uniformly bounded. The program
enters through the dimension, which grows doubly exponentially with the
index of the program. The proof adapts the folding identity of
Du~\cite{Du} and simulates a counter machine by paperfolding sequences.

Li~\cite[Theorem~1]{LiFixed} fixes the dimension as well. For dyadic
\(0<t\le1/2\), strict stability of a nonnegative pair \(\{A,B+tC\}\)
is complete for computably enumerable problems. Both generators are
nilpotent, all products are uniformly bounded and every nonempty
product is Schur. This proof also encodes the computation in
paperfolding sequences.

All three preprints report Lean formalizations. It appears that
Tanaka~\cite{Tanaka} and Li~\cite{LiFixed} were not aware of the result
posted by Chen~\cite{Chen}. Similarly, the papers of Du~\cite{Du} and
Li~\cite{Li} on the finiteness property discussed below were apparently
written without knowledge of Chen's results.

Theorem~\ref{thm:main} gives an independent proof of undecidability in
the setting of Chen, where the number and the order of the matrices may
vary. It uses paperfolding sequences and a queue in place of the
ternary hierarchy. Theorem~\ref{thm:line} extends undecidability to
pairs of strictly positive rational matrices in every sufficiently
large dimension. Even with entries arbitrarily close to \(1/d\), we can
prescribe the row and column sums in \eqref{eq:margins}. We also show
that moving just one exceptional column sum can turn a problem settled
by a sign test into an undecidable one.

\paragraph{Approximation and exact decisions.}
The two product searches explain why one can approximate \(\jsr\)
to arbitrary accuracy. Keep the smallest upper bound obtained from
norms and the largest lower bound obtained from spectral radii.
Both converge to \(\jsr\). In the boundary case \eqref{eq:boundary},
every such interval contains one and also numbers below one.
Approximation itself has a complexity cost. Tsitsiklis and
Blondel~\cite[Theorem~1]{TB97} show that, unless
\(\mathrm P=\mathrm{NP}\), no algorithm approximates the joint
spectral radius of two binary matrices to prescribed relative
accuracy in time polynomial in the bit lengths of the matrices
and the tolerance.

\paragraph{Finiteness.}
The \emph{finiteness property} means that some nonempty word \(w\)
satisfies \(\rho(A_w)^{1/|w|}=\jsr(\cA)\). Under this hypothesis
the two searches decide strict stability
\cite[Proposition~1]{JB}. Bousch and Mairesse~\cite{BM} disproved the
conjecture of Lagarias and Wang~\cite{LW} that every finite family
of real matrices has this property. Hare, Morris, Sidorov and
Theys~\cite{HMST} gave an explicit real pair of order two.
Jungers and Blondel~\cite[Theorem~1]{JB} proved that universal
finiteness for nonnegative rational families is equivalent to
universal finiteness for pairs of binary matrices, with no fixed
bound on the dimension.

Recent preprints show that this property fails for rational matrices.
Chen~\cite[Theorem~2]{Chen} constructs a nonnegative rational pair
satisfying \eqref{eq:boundary}. Replacing each letter by a block of
three letters reproduces the pair at a new parameter, which gives the
hierarchy modulo powers of three. Du~\cite[Theorem~1]{Du} proposes a
strictly positive rational pair satisfying \eqref{eq:boundary}. Du's
construction uses an identity that halves the length of certain words
while squaring a parameter.
Li~\cite[Theorem~1]{Li} constructs a strictly positive integer pair
with transcendental joint spectral radius. Every normalized product
radius is algebraic, so none can attain this value. Normalizing that
pair to joint radius one would lose rationality. A later paper of
Li~\cite[Theorem~2]{LiFixed} gives a strictly positive rational pair
of order \(1764\) satisfying \eqref{eq:boundary}.

We adapt Du's identity, coefficient estimates, cutting argument and
rational descent in Appendix~\ref{sec:folding}.

\subsection{How the reduction works}

\paragraph{From sequences to matrices.}
A paperfolding sequence has a freely chosen sign at each dyadic
depth. For instance, at phase zero the signs at positions
\(1,2,4,8,\ldots\) are the successive instructions. A finite graph
writes sign words on several tracks. We seek a path, infinite in
both directions, that writes a paperfolding sequence on every track.
Section~\ref{sec:tracks} converts this question into a test for joint
radius one. The key estimate bounds how often a forbidden block
can occur in a word whose product norm stays above a given
threshold. This estimate lets us find a common valid window on
all tracks even when their word lengths differ.

\paragraph{From computation to a path.}
A queue starts with four symbols and at each step removes one
symbol and appends two. The symbols appended at step \(\ell\) are
read at steps \(2\ell+3\) and \(2\ell+4\). We store the transition
at step \(\ell\) in the instructions at depth \(\ell\) on several
tracks. The graph must compare this transition with its two
successors in the queue, although it can observe only local signs
and has no prescribed starting vertex.

The graph reads some tracks at a base speed of \(16c\) signs per
step, where \(c=1,2,\ldots\), and adjusts the speed by one sign
at each step. The adjustments accumulate. At time \(n=2^{2\ell-1}\)
in a synchronized path, one group of tracks has total adjustment zero.
The positions \(16cn=2^{2\ell+3}c\) for \(c=1,2\) have the two
child depths. A second group has total adjustment \(\pm2^\ell\),
so the positions \(16cn\pm2^\ell\) have the parent depth \(\ell\).
Sections~\ref{sec:queue}--\ref{sec:graph} show how to synchronize
the tracks and use these comparisons to prove Theorem~\ref{thm:main}.

\paragraph{From a graph to a fixed pair.}
Section~\ref{sec:line} fixes a universal machine and marks the steps
of one graph at a spacing determined by its input. Auxiliary matrices
select that spacing. An encoding by binary words then replaces the
edge matrices by two positive generators and preserves the threshold
at one. We then enlarge the matrices and prescribe their row
and column sums without changing the joint spectral radius.
Section~\ref{sec:lean} explains how to check the
\href{\leanrepo/tree/\leancommit}{Lean proofs}.

\section{From paperfolding sequences to matrix products}\label{sec:tracks}

We first separate the matrix argument from the computation. Given a
graph that writes signs on several tracks, we construct a finite matrix
family. Its joint spectral radius is one exactly when some path writes a
paperfolding sequence on every track. The graph will have no designated
initial or terminal vertex.

\subsection{Directives, phases and finite words}

The graph will have to read a sequence without knowing where the
reading began. To describe the starting position, we need only its
residue modulo each power of two. A \(2\)-adic integer \(z\in\Z_2\)
is such a list of residues, with each residue modulo \(2^{j+1}\)
reducing to the preceding one modulo \(2^j\). Convergence means
eventual agreement modulo each \(2^j\). A diagonal subsequence
argument gives compactness, and the ordinary integers are dense
because they realize every finite prefix of a compatible list.
For nonzero \(z\) write \(z=2^k u\), with \(u\) odd and \(k=\nu_2(z)\).
An odd element is invertible in \(\Z_2\). Write
\[
 \chi(u)=
 \begin{cases}
 1& u\equiv1\pmod4,\\
 -1& u\equiv3\pmod4 .
 \end{cases}
\]
Thus \(\chi\) is multiplicative on the odd elements.

For a \emph{directive} \(b=(b_0,b_1,\ldots)\) of signs define
\begin{equation}\label{eq:paperfolding}
                f_b(2^k u)=b_k\chi(u) \qquad (u\text{ odd}).
\end{equation}
At zero allow either sign, fixed once for the sequence in question.
Let \(X\) consist of the two-sided sequences
\(x(n)=f_b(\xi+n)\), \(n\in\Z\), over all directives \(b\) and
all \emph{phases} \(\xi\in\Z_2\).
This is the two-sided version of the generalized paperfolding
sequences, with the instruction indexing of \cite[Section~1]{Shallit}.
The \emph{depth} of position \(n\) is \(\nu_2(\xi+n)\), with
\(\nu_2(0)=\infty\). The table shows the first eight positive positions
at phase zero.
\[
\begin{array}{c|rrrrrrrr}
 n & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8\\
 \nu_2(n) & 0 & 1 & 0 & 2 & 0 & 1 & 0 & 3\\
 x(n) & b_0 & b_1 & -b_0 & b_2 & b_0 & -b_1 & -b_0 & b_3
\end{array}
\]
Thus \(x(2^k)=b_k\). The positions at each fixed depth carry
alternating copies of the corresponding instruction and its negative.

The space \(X\) is compact in the topology of agreement on finite
windows. The conditions on the signs, directive and phase define a
closed set in a compact product, since each nonzero argument in
\eqref{eq:paperfolding} fixes a sign locally. The projection onto
the signs is therefore compact. Shifting the sequence adds one to its
phase. A finite word is a \emph{factor} of \(X\) if it occurs in one of
these sequences. A two-sided sequence belongs to \(X\) if and only if
each of its finite words is a factor of \(X\), by compactness and shift
invariance.

We will use two finite tests for this language. Membership of a word
of length \(l\) is decidable. Choose \(2^j\ge l\), try each starting
phase modulo \(2^{j+1}\) and each prefix \(b_0,\ldots,b_{j-1}\).
These data fix the signs except possibly at the unique argument
divisible by \(2^j\). Either sign can be realized there by extending
the directive or by the choice at zero.

The second test reads depths without knowing the directive.
\begin{lemma}\label{lem:depth}
For \(a\ge0\), a factor of length \(8\cdot2^a\) identifies the positions
of each depth \(0,\ldots,a\) in every occurrence of the factor.
\end{lemma}
\begin{proof}
The signs on the parity with odd arguments alternate. On the remaining
parity, division of the arguments by two gives a paperfolding sequence
with the first directive sign removed. No four consecutive signs of a
paperfolding sequence can alternate, since two of those signs at
distance two have odd arguments and opposite values. Thus in a word of
length eight exactly one of its two parity subsequences alternates.
This identifies depth zero. Apply the same test successively to the
remaining subsequences.
\end{proof}

\subsection{A rational pair detecting forbidden factors}

The following proposition specifies all the properties required of the
two matrices. We give the proof in Appendix~\ref{sec:folding} so that
the reduction can be read independently of the construction.

\begin{proposition}\label{prop:clock}
For each rational \(0<\lambda\le10^{-20}\) one can compute strictly
positive rational matrices \(A_+(\lambda),A_-(\lambda)\) of order
\(27\,648\) with the following properties. Let \(A_w\) denote the
product for a sign word \(w\), in displayed order.
\begin{enumerate}
\item Every nonempty product is Schur and there is a constant \(K\)
such that \(\|A_w\|_\infty\le K\) for all \(w\).
\item There is a constant \(c>0\) such that
\(\|A_w\|_\infty\ge c\) for every factor \(w\) of \(X\).
\item For each integer \(l\ge1\) and each \(\delta>0\) there is a
constant \(C_{l,\delta}\) such that every word \(w\) with
\(\|A_w\|_\infty\ge\delta\) has at most \(C_{l,\delta}\) occurrences
of length-\(l\) words that are not factors of \(X\).
\end{enumerate}
In a common rational basis the two generators are polynomial in
\(\lambda\), both with constant term \(E_{11}\), the projection onto
the first coordinate.
\end{proposition}

The constants may depend on \(\lambda\). Since \(X\) has factors
of every length, the first two properties give \(c\le M_n\le K\).
Taking \(n\)-th roots shows that the pair has joint spectral radius
one. The third property bounds the total number of forbidden starts,
including overlaps. This will let us find a window of edges that is
simultaneously valid on tracks of different lengths.

\subsection{The graph construction}

Let \(G\) be a finite directed graph. Each edge \(e\) carries a tuple
of nonempty sign words \((w_1(e),\ldots,w_q(e))\), one per track,
where \(q\ge1\). A path concatenates these words separately on each
track. Call a bi-infinite path \emph{admissible} if each concatenation
belongs to \(X\). Set the origin of each concatenation at the beginning
of the word carried by the edge at time zero.

\begin{proposition}\label{prop:path}
One can compute from \(G\) a finite nonempty family of nonnegative
rational matrices with uniformly bounded products, all nonempty
products Schur, and joint spectral radius at most one. Its joint
spectral radius is one if and only if \(G\) admits an admissible
bi-infinite path.
\end{proposition}

\begin{proof}
Fix \(\lambda\) as in Proposition~\ref{prop:clock}. An edge
\(e\) from \(s\) to \(t\) gives the matrix
\begin{equation}\label{eq:edge}
              B_e=E_{st}\otimes\bigotimes_{i=1}^q A_{w_i(e)},
\end{equation}
where \(E_{st}\) has its single one in row \(s\), column \(t\) in the
vertex space. If there are no edges, use the single \(1\times1\) zero
matrix. Incompatible junctions give zero. On a path the product has the
matrix unit of its endpoints and the products of its track words as
tensor factors. The maximum absolute row-sum norm multiplies on tensor
products, so the bound is \(K^q\). Distinct endpoints give a square-zero
product. On a closed path the spectral radius is the product of the
track spectral radii and is strictly below one. Thus all products of
positive length are Schur. An admissible path gives products of every
length with norms at least \(c^q\), hence joint spectral radius one.

Conversely, suppose the joint spectral radius is one. For each length
\(n\) some product has norm at least one. It comes from a path on which
every track has product norm at least \(K^{1-q}\). Let \(D\) be the
maximum length of an edge word. Each track has length between \(n\)
and \(Dn\). Fix an integer \(r\ge1\) and consider a window of \(2r+1\)
edges about a possible center. Its word on each track has length
at most \(l=(2r+1)D\). Distinct centers give distinct starting
positions on each track, since each edge advances every track.
Part~3 of Proposition~\ref{prop:clock} thus bounds the number of
centers at which at least one track gives a forbidden word by
\[
                       q\sum_{j=1}^{l} C_{j,K^{1-q}} .
\]
This bound is independent of \(n\). For \(n\) large enough, at least
one of the \(n-2r\) centers therefore works on every track.

Choose such a window for each \(r\) and put its center at time zero.
By passing to a diagonal subsequence we obtain a bi-infinite path
whose every finite window occurs in the selected windows. Every track
advances by at least one sign per edge, so every finite block on it
occurs in a tested word and is a factor of \(X\). Hence the path is
admissible.
\end{proof}

In particular, the absence of an admissible path implies strict
stability under \emph{unrestricted} switching. The matrix units in
\eqref{eq:edge} implement the graph without imposing admissibility as
a promise on switching signals.

\section{A computation indexed by depth}\label{sec:queue}

By Proposition~\ref{prop:path}, it suffices to construct a graph
that admits a path exactly when a given machine runs forever.
We first describe the computation we want the path to encode.
We store one label at each positive paperfolding depth \(\ell\).
Each label records a step of a queue that reads one symbol and
appends two. We must check the state passed to the next step and
the two symbols passed to later steps.

The queue starts with four symbols. Since it reads symbols in the
order in which they enter the queue, the first four steps read
the initial symbols, steps 5 and 6 read the output of step 1,
steps 7 and 8 read the output of step 2, and so on.
Thus the two symbols written at step \(\ell\) are read at steps
\(2\ell+3\) and \(2\ell+4\). We call these steps the children
of \(\ell\).

\begin{lemma}\label{lem:queue}
From a deterministic Turing machine and its input we can compute a
nonempty finite alphabet \(\cD\), four labels \(d_1,\ldots,d_4\),
and relations \(H\subseteq\cD^2\), \(C\subseteq\cD^3\) such that
there exists a labeling \((a_\ell)_{\ell\ge1}\) satisfying
\begin{equation}\label{eq:queue}
 \begin{aligned}
 a_i&=d_i &&(1\le i\le4),\\
 (a_\ell,a_{\ell+1})&\in H &&(\ell\ge1),\\
 (a_\ell,a_{2\ell+3},a_{2\ell+4})&\in C &&(\ell\ge1)
 \end{aligned}
\end{equation}
if and only if the machine runs forever. The prescribed four labels
satisfy their three mutual adjacency conditions.
\end{lemma}

\begin{proof}
We first express infinite queue runs by the two relations in
\eqref{eq:queue}. We then construct a queue that simulates the machine.
The current state and front symbol determine the transition. If no
transition is defined, the queue stops.

\smallskip\noindent
\emph{Encoding the queue transitions.}
Take \(\cD\) to be the set of transitions. A transition \(a\) takes
the control from state \(s(a)\) to state \(t(a)\), removes the front
symbol \(u(a)\) and appends the two-letter word \(v(a)\). Define
\[
 \begin{aligned}
 (a,b)\in H&\quad\Longleftrightarrow\quad t(a)=s(b),\\
 (a,b,d)\in C&\quad\Longleftrightarrow\quad v(a)=u(b)u(d).
 \end{aligned}
\]
Each transition increases the queue length by one. Just before
transition \(\ell\) the queue contains \(\ell+3\) symbols.
Suppose the labels satisfy \eqref{eq:queue}, with \(s(d_1)\) the
initial state and \(u(d_1)\cdots u(d_4)\) the initial queue. We
claim that just before step \(\ell\) the control is in state
\(s(a_\ell)\) and the queue is
\begin{equation}\label{eq:pending}
        u(a_\ell)\,u(a_{\ell+1})\cdots u(a_{2\ell+2}).
\end{equation}
This holds by construction at \(\ell=1\). Removing the first symbol
and appending \(v(a_\ell)=u(a_{2\ell+3})u(a_{2\ell+4})\) by \(C\)
gives \eqref{eq:pending} at the next step. The relation \(H\)
gives the next state.
Conversely, in an infinite run every appended symbol eventually reaches
the front. The symbols written at step \(\ell\) are read at steps
\(2\ell+3\) and \(2\ell+4\), proving the child relation.

\smallskip\noindent
\emph{Simulating a Turing machine.}
Use two stacks for the tape on either side of the head and retain
the scanned symbol and machine state in finite control. A move pushes
the written symbol onto one stack and pops the other. An empty stack
returns a blank. Encode a stack as a nonnegative integer in a fixed
base larger than the number of tape symbols, using nonzero digits for
all symbols, with the top digit least significant. A push multiplies by
the base and adds a digit. A pop divides by the base and returns the
remainder. One scratch counter suffices for these operations.
Multiplication transfers one unit at a time into the scratch counter,
adding as many units as the base at each transfer. Division transfers
one unit per complete group of that size and retains the remainder in
the control. Moving the result back clears the scratch counter. Thus
three counters with increments and conditional decrements simulate the
machine, with finitely many counter operations per simulated step.

Ignoring a disposable symbol \(E\), represent the three counters by
\[
                    \#_1 X_1^{c_1}\#_2 X_2^{c_2}\#_3 X_3^{c_3}\%.
\]
One scan up to and including the terminator \(\%\) simulates one
counter instruction. By default the control copies the symbol it
reads. To increment \(c_i\), append \(\#_i X_i\) on reading
\(\#_i\). For a conditional
decrement, suppress the first \(X_i\) if present, and remember whether
it was present. At the terminator choose the next instruction and
copy the terminator. Pad every output on the right with \(E\)'s to
length two. Reading \(E\) in an active state outputs \(EE\) and
leaves the state unchanged. A halting state has no transition.
Each scan ends after finitely many steps because the old terminator
precedes every new output. Erasing the disposable symbols then gives
the displayed word for the updated counters. This proves the required
equivalence of infinite runs.

\smallskip\noindent
\emph{Initialization.}
Let \(I\) be the initial counter word and let \(m_0=\max(8,|I|)\).
Start with four fresh dummy symbols \(DDDD\). In a chain of \(m_0-4\)
transitions, read \(D\) and append \(DD\) at each step, leaving
\(m_0\) copies of \(D\). In the next \(m_0\) transitions read those
copies and append the successive pairs of \(I E^{2m_0-|I|}\).
The control now enters the simulation. Use a separate state for each
preparatory step and take the first four transitions as \(d_1,\ldots,d_4\).
They have input \(D\) and consecutive states even when the simulated
machine halts immediately. The induction in \eqref{eq:pending} now
identifies the labelings in \eqref{eq:queue} with infinite runs.
\end{proof}

\section{Synchronizing the phases}\label{sec:phase}

The relation \(C\) in \eqref{eq:queue} compares a depth \(\ell\)
with depths \(2\ell+3\) and \(2\ell+4\). To read such widely separated
depths in one step, the graph varies the speeds at which it reads four
paperfolding sequences. A fifth sequence, called the source, controls
these speeds.

There is a difficulty with this plan. An admissible path can start at
any phase on each track. Even a shift by one can turn a position of
large depth into a position of depth zero. We give a test on the five
current signs that forces the phases to approach zero together.
We then show that two target directives remain free to carry data.

Let the source be \(x(n)=f_b(\xi+n)\), \(n\in\Z\). Choose signs \(h\) and
\(r(0)\), and put
\[
 r(n)=x(n)r(n-1),\qquad p(n)=h(-1)^n.
\]
Given \(x(n)\), the graph only needs the two stored signs \(r(n-1)\)
and \(p(n)\) to compute \(r(n)\) and \(p(n+1)\). To describe the cumulative
effect of these updates on the reading positions, define
\[
 \begin{aligned}
 R(n)&=\sum_{i=0}^{n-1}r(i), & T(n)&=\sum_{i=0}^{n-1}p(i)r(i),\\
 U(n)&=\tfrac12\bigl(R(n)+T(n)\bigr),&
 V(n)&=\tfrac12\bigl(R(n)-T(n)\bigr).
 \end{aligned}
\]
For \(n<0\) a sum denotes minus the sum from \(n\) to \(-1\).
The sums \(U,V\) split \(R\) into the terms with \(p(i)=1\) and
the terms with \(p(i)=-1\), respectively.

For each \(W\in\{R,T,U,V\}\) take a positive integer \(j_W\), a directive
\(c_W\) and an initial phase \(\delta_W\in\Z_2\). The observed target sign is
\[
              Y_W(n)=f_{c_W}\bigl(\delta_W+16j_W n+W(n)\bigr).
\]
The reading position advances by \(16j_W+W(n+1)-W(n)\), a positive
integer determined by \(r(n)\) and \(p(n)\). The graph can therefore
implement these advances without keeping any of the four sums in
memory. Write
\[
             P(n)=Y_R(n)Y_T(n),\qquad Q(n)=Y_U(n)Y_V(n).
\]

\begin{proposition}\label{prop:sync}
Suppose
\begin{equation}\label{ph:test}
              x(n)\in\{P(n),Q(n)\}\qquad(n\in\Z).
\end{equation}
If \(\xi=0\), then \(\delta_W=0\) for every \(W\). More generally, along
any sequence of integers \(t\) such that \(\xi+t\to0\) in \(\Z_2\), we have
\[
                \delta_W+16j_W t+W(t)\longrightarrow0
                \qquad\text{for every }W.
\]
\end{proposition}

To prove the proposition we first take \(\xi=0\) and recover the
binary digits of the four phases by induction. Suppose the lowest
\(k\) digits vanish. At times \(4^k m\), all four sums are divisible
by \(2^k\). After division by \(2^k\), the linear terms in the target
positions vanish modulo 16. This explains the factor 16 in the speeds.
Lemma~\ref{ph:residues} supplies all the residue pairs needed for the
test. Lemma~\ref{ph:parity} shows that the next phase digits must all
vanish, even though \eqref{ph:test} does not specify which product
agrees with \(x(n)\).

\subsection{Sums at multiples of four}

Assume \(\xi=0\). The successive quotients \(r(m)/r(m-1)=x(m)\)
form a paperfolding sequence. We show that this property persists
when we take every second term. To iterate this observation,
let \(g\) be any sign sequence satisfying
\(g(m)g(m-1)=f_\beta(m)\) for \(m\ne0\). Denote its sums by
\[
 \begin{aligned}
 S(m)&=\sum_{i=0}^{m-1}g(i), &
 D(m)&=\sum_{i=0}^{m-1}(-1)^i g(i),\\
 \binom{E(m)}{O(m)}&=L\binom{S(m)}{D(m)},&
 L&=\frac12\begin{pmatrix}1&1\\1&-1\end{pmatrix}.
 \end{aligned}
\]
Thus \(E,O\) sum the terms at even and odd indices, respectively.
Primes denote the corresponding data for \(g'(m)=g(2m)\).
Since \(g(2m+1)=\beta_0(-1)^m g'(m)\), we obtain
\begin{equation}\label{ph:half}
 \begin{aligned}
 \beta'_0&=\beta_0\beta_1,&
 \beta'_i&=-\beta_0\beta_{i+1}\quad(i\ge1),\\
 E(2m)&=S'(m),& O(2m)&=\beta_0D'(m).
 \end{aligned}
\end{equation}
Indeed, the quotient at \(m\ne0\) of the new sequence is the product of
the old quotients at \(2m-1\) and \(2m\), the first of which equals
\(\beta_0(-1)^{m-1}\). The second line follows by summation.

Taking every fourth term gives a simpler relation. It scales the
sums by two and may exchange them or change their signs. Indeed,
applying~\eqref{ph:half} twice gives
\[
 \binom{S(4m)}{D(4m)}
   =2C(\beta)\binom{S''(m)}{D''(m)},\qquad
 C(\beta)=
 \begin{cases}
 \begin{pmatrix}1&0\\0&\beta_0\beta_1\end{pmatrix}&\text{if }\beta_0=1,\\[3pt]
 \begin{pmatrix}0&\beta_0\beta_1\\1&0\end{pmatrix}&\text{if }\beta_0=-1.
 \end{cases}
\]
For \(g_k(m)=r(4^k m)\) denote the directive of its quotients by
\(\beta^{(k)}\) and its sums by \(S_k,D_k,E_k,O_k\).
Starting with \(\beta^{(0)}=b\) and \(M_0=\operatorname{diag}(1,h)\), put
\[
       M_{k+1}=M_k C(\beta^{(k)}),\qquad N_k=L M_k L^{-1}.
\]
Induction gives
\begin{equation}\label{ph:scale}
 \binom{R(4^k m)}{T(4^k m)}=2^k M_k\binom{S_k(m)}{D_k(m)},\qquad
 \binom{U(4^k m)}{V(4^k m)}=2^k N_k\binom{E_k(m)}{O_k(m)}.
\end{equation}
Both \(M_k\) and \(N_k\) are signed permutation matrices. Conjugation by \(L\)
interchanges the coordinate swap and \(\operatorname{diag}(1,-1)\), and
fixes \(-I\). These three matrices generate all signed permutations in
dimension two.

We will also need the character \(\chi\) of the odd parts of the sums.
For odd \(u\), the sums \(S(u),D(u)\) are odd and
\(E(u)\equiv(u+1)/2\pmod 2\). Since \(\chi(v)=(-1)^{(v-1)/2}\)
for odd integers \(v\), the relation \(S+D=2E\) gives the first of
the identities
\begin{equation}\label{ph:characters}
 \chi(S(u))\chi(D(u))=(-1)^{E(u)-1}=\chi(u),\qquad
 \chi(E(2u))\chi(O(2u))=\beta_0\chi(u).
\end{equation}
The second identity follows from the first applied to \(g'\)
and~\eqref{ph:half}.

\subsection{The two sums visit all residue pairs}

After the scaling in \eqref{ph:scale}, the four corrections to
the linear reading positions depend on just two sums, \(E_k\) and \(O_k\).
These sums can take any prescribed pair of residues modulo 16,
or more generally modulo any power of two.
Multiplying both sums by the current sign \(g(m)\) gives a recursion
that distinguishes even and odd times.

\begin{lemma}\label{ph:residues}
For every \(a\ge0\), the vectors \(g(m)(E(m),O(m))^\top\),
\(0\le m<4^a\), represent every pair modulo \(2^a\) exactly once.
The unnormalized pairs \((E(m),O(m))\) at positive times \(m\) also
visit every residue pair modulo \(2^a\).
\end{lemma}

\begin{proof}
Set \(Z(m)=g(m)(E(m),O(m))^\top\). In the recursion the time interval
doubles at each step, whereas the number of residue pairs quadruples
when we double the modulus. To match these counts we insert one
intermediate lattice at each scale. Put
\[
 \Lambda_{2a}=2^a\Z^2,\qquad
 \Lambda_{2a+1}=2^a\{(u,v)\in\Z^2:u\equiv v\pmod2\}.
\]
For \(H=\left(\begin{smallmatrix}1&1\\ \beta_0&-\beta_0\end{smallmatrix}\right)\)
and \(e_1=(1,0)^\top\), equation~\eqref{ph:half} yields
\[
 Z(2l)=HZ'(l),\qquad
 Z(2l+1)=\beta_0(-1)^l\bigl(HZ'(l)+e_1\bigr).
\]
We prove simultaneously for all \(g\) that \(Z(m)\), \(0\le m<2^j\),
represents every class modulo \(\Lambda_j\) once. The claim holds for
\(j=0\). Since
\(H\Z^2=\Lambda_1\) and \(H\Lambda_1=2\Z^2\), we have
\(H\Lambda_{j-1}=\Lambda_j\) for \(j\ge1\). By induction the even indices
give precisely the classes with equal coordinate parities. Adding \(e_1\)
gives the remaining classes. The sign in the odd formula permutes these
classes. For \(j=1\) there is only one such class. For \(j\ge2\) the second
coordinate modulo two is well defined and equals \(l\bmod 2\), since
the two coordinates of \(Z'(l)\) sum to \(g'(l)S'(l)\).
Negation preserves this parity, so the sign operation is an involution.

To remove the normalizing sign, fix \(0\le i<4^a\) and translate by
\(m_0=4^{a+1}q\) with \(q\) a positive integer. Both sums at \(m_0\)
vanish modulo \(2^a\) by the four-step recursion, applied to \(g\) in
place of \(r\) with \(h=1\). The quotient signs at \(m_0+j\) and \(j\)
agree for \(1\le j\le i\), since the translation preserves the odd parts
modulo four. Hence
\[
       \binom{E(m_0+i)}{O(m_0+i)}
       \equiv g(m_0)g(0)\binom{E(i)}{O(i)}\pmod{2^a}.
\]
As \(q\) varies, \(g(4^{a+1}q)\) takes both signs. Indeed, its successive
quotients alternate on the odd indices by repeated use of~\eqref{ph:half}.
Choose \(q\) so that \(g(m_0)g(0)=g(i)\). This realizes the class
of \(Z(i)\) at the positive time \(m_0+i\).
\end{proof}

\subsection{A comparison modulo 16}

For \(e=E_k(m)\) and \(o=O_k(m)\), the other two sums are
\(S_k(m)=e+o\) and \(D_k(m)=e-o\). Thus the two products in
\eqref{ph:test} depend on the same pair \((e,o)\) in different
coordinates. The following lemma uses this difference to determine
the parities of four unknown offsets. We only compare arguments of
valuation at most two. At such arguments the residue modulo 16
determines the paperfolding sign for a fixed directive.

\begin{lemma}\label{ph:parity}
Let \(F_1,\ldots,F_4\) be paperfolding functions, each with its own
directive, and let \(\alpha_1,\ldots,\alpha_4\in\Z_2\).
For integers \(e,o\) of opposite parity let \(X_*(e,o)\) be constant
on each of the two parity classes. For \(e,o\) both odd let
\(X_*(e,o)=\lambda\chi(e)\chi(o)\), with \(\lambda\) a fixed sign.
Suppose on these three classes that
\begin{equation}\label{ph:comparison}
 X_*(e,o)\in
 \bigl\{ F_1(\alpha_1+e+o)F_2(\alpha_2+e-o),\,
         F_3(\alpha_3+e)F_4(\alpha_4+o)\bigr\}
\end{equation}
whenever none of the four arguments is divisible by eight.
Then all four offsets \(\alpha_i\) are even.
\end{lemma}

\begin{proof}
The idea is to find a diagonal on which the first product disagrees
with the source sign. The second product must then agree with the
source wherever all four factors are specified.

Fix one of the three classes and write \(e=e_0+2s,\ o=o_0+2t\) with
\(e_0,o_0\in\{0,1\}\). The two products take the form
\[
                 C(s+t)D(s-t),\qquad A(s)B(t),
\]
and \(X_*\) is constant or a fixed sign times \((-1)^{s+t}\).
Leave a factor unspecified wherever its argument in~\eqref{ph:comparison}
is divisible by eight.

A factor with odd argument alternates in its integer variable. A factor
with even argument has the form
\begin{equation}\label{ph:factor}
                      j\longmapsto F_i(2^d(z+j))
                      \qquad(z\in\Z_2)
\end{equation}
with \(d=1\). We also use this form with \(d=2\).
For either \(d\), on the parity where \(z+j\) is odd the factor is
specified and reverses sign between \(j\) and \(j+2\). We call this its
alternating parity. For \(d=1\) the other parity subsequence has
form~\eqref{ph:factor} with \(d=2\). Thus both parity subsequences
of a \(d=1\) factor take both signs at specified positions.

\smallskip\noindent
\emph{The first two offsets have equal parity.}
Suppose that \(\alpha_1,\alpha_2\) have opposite parity.
Exactly one of \(C,D\) has form~\eqref{ph:factor}. On fixing its
diagonal variable \(s+t\) or \(s-t\), both the other factor and \(X_*\)
are constant, since \(s+t\) and \(s-t\) have the same parity.
Increasing that variable by two on its alternating parity reverses the
first product and preserves \(X_*\). Thus on one entire diagonal
the first product is specified and disagrees with \(X_*\).
Along this diagonal \(A(s)B(t)\) must be constant wherever specified.
If just one of \(A,B\) has form~\eqref{ph:factor}, move along the
diagonal by changing its variable by two on its alternating parity.
This reverses the second product because the other variable changes
by \(\pm2\) and the other factor stays fixed.
It follows that \(\alpha_3+e\) and \(\alpha_4+o\)
must have equal parity on the chosen class. This cannot hold both for
opposite parities of \(e,o\) and for two odd coordinates.
Hence \(\alpha_1,\alpha_2\) have equal parity.

\smallskip\noindent
\emph{All four offsets are even.}
Suppose some offset is odd. If \(\alpha_1,\alpha_2\) are odd, choose
opposite parities for \(e,o\) with \(\alpha_3+e\) even. If
\(\alpha_1,\alpha_2\) are even, take \(e,o\) both odd.
In either case \(C,D\) and at least one of \(A,B\) have
form~\eqref{ph:factor} with \(d=1\).
Restrict further to \(s=s_0+2u,\ t=t_0+2v\) for \(s_0,t_0\in\{0,1\}\).
On each of these four grids \(X_*\) is constant.

If \(C,D\) have the same alternating parity, take the two grids with
\(s+t\) of that parity. The first product is constant on each grid,
since the variable signs multiply to \((-1)^{u+v}(-1)^{u-v}=1\).
Translation by \((1,1)\) in \((s,t)\) takes one grid to the other,
reverses the product and preserves \(X_*\). On the grid of disagreement
fix one of \(A,B\) at a specified value and vary the other, chosen to
have form~\eqref{ph:factor}, through two specified opposite values.
This contradicts~\eqref{ph:comparison}.

If \(C,D\) have different alternating parities, on each grid one
restricted factor alternates and the other has form~\eqref{ph:factor}
with \(d=2\). Choose \(s_0,t_0\) independently so that one of the
restricted factors of \(A(s)B(t)\) also has this latter form and the
other is constant or alternating. As in the first diagonal argument,
there is a line \(u+v=w\) or \(u-v=w\) on which the
first product is specified and disagrees with \(X_*\). Along this
diagonal vary the variable of the \(d=2\) factor in the second product
by two on its alternating parity. The other variable changes by
\(\pm2\), preserving the other factor. Again the second product takes
both signs at specified positions, a contradiction.
\end{proof}

\subsection{Recovering the phases}

We can now perform the induction. At each scale the residue lemma
lets us apply the comparison lemma to one new digit of each phase.

\begin{proof}[Proof of Proposition~\ref{prop:sync}]
Take \(\xi=0\). Assume \(2^k\) divides every \(\delta_W\), as it does
for \(k=0\). At times \(n=4^k m\) divide the target arguments by \(2^k\)
and drop the first \(k\) signs of each target directive. The linear
terms \(16j_W 2^k m\) disappear modulo 16. By~\eqref{ph:scale}, the
four remaining arguments consist of the offsets \(\delta_W/2^k\)
plus the terms
\[
             e+o,\quad e-o,\quad e,\quad o,\qquad
             e=E_k(m),\quad o=O_k(m),
\]
up to signs and permutations within pairs. Permute within each pair
to restore this order. For a negative coefficient negate the entire
argument and the directive, using \(\chi(-u)=-\chi(u)\) on odd units.
This may negate an offset but preserves its parity.

By Lemma~\ref{ph:residues} all residue pairs modulo 16 occur for
\(m>0\). To determine the source sign, note that the parity of
each sum \(e,o\) is the parity of its number of terms,
\(\lceil m/2\rceil,\lfloor m/2\rfloor\), respectively.
When \(e,o\) have opposite parity, \(m\) is odd and
\(o\equiv(m-1)/2\pmod2\), giving \(x(4^k m)=b_{2k}(-1)^o\).
When both are odd, \(m=2u\) for odd \(u\). By~\eqref{ph:characters},
\[
        x(4^k m)=b_{2k+1}\chi(u)
                =b_{2k+1}\beta^{(k)}_0\chi(e)\chi(o).
\]
Thus the source has exactly the dependence on the residues required
by Lemma~\ref{ph:parity}. Whenever all four reduced arguments are
nonzero modulo eight, their signs are determined modulo 16, and
\eqref{ph:test} implies~\eqref{ph:comparison}. The lemma gives
\(2^{k+1}\mid\delta_W\) for every \(W\). Induction proves the assertion
at phase zero.

For general \(\xi\), translate time by \(t\) and recenter each target
sequence at its current reading position. The new source phase is
\(\xi+t\), the parity sign becomes \(h(-1)^t\), and the target phases
become \(\delta_W+16j_W t+W(t)\) by additivity of the sums.
Along any sequence with \(\xi+t\to0\), every accumulation point of
the four phases can be realized in a joint limit of the translated
sequences, phases and state signs by compactness. The paperfolding
rule is closed, and all recursions and tests persist at each fixed
time. The centered case forces all four limiting phases to vanish.
Since the phase space is compact, the entire sequence of phase
vectors converges to zero.
\end{proof}

\subsection{Reading depths and choosing directives}

We now set the source and all target phases to zero. At source depth
\(2k\) we will arrange for \(P\) to agree with the source. At depth
\(2k+1\) we will use \(Q\). In each case we need to prescribe only
the product of two directive signs, which leaves one of them free.

\begin{lemma}\label{ph:depths}
Fix \(b,r(0),h\) and the positive integers \(j_W\). For each \(k\ge0\)
there are signs \(A_k,B_k\), independent of the target directives and
of the \(j_W\), with the following properties for every odd \(u\).
\begin{enumerate}
\item At \(n=4^k u\), both \(R(n),T(n)\) have valuation \(k\).
If \(c_R(k)c_T(k)=A_k\), then \(P(n)=x(n)\).
\item At \(n=2\cdot4^k u\), both \(U(n),V(n)\) have valuation \(k\).
One of \(R(n),T(n)\) has valuation \(k+1\) and the other is divisible
by \(2^{k+2}\). For \(u=1\) the pair is a signed permutation of
\((0,2^{k+1})\). If \(c_U(k)c_V(k)=B_k\), then \(Q(n)=x(n)\).
\end{enumerate}
In particular we may choose \(c_R,c_U\) arbitrarily and impose
\begin{equation}\label{ph:choices}
          c_R(k)c_T(k)=A_k,\qquad c_U(k)c_V(k)=B_k
          \qquad(k\ge0)
\end{equation}
to satisfy~\eqref{ph:test} with suitable signs at zero.
\end{lemma}

\begin{proof}
Let \(a_k,d_k\) be the products of the two nonzero entries of \(M_k,N_k\),
respectively. Set
\[
              A_k=a_k b_{2k},\qquad
              B_k=d_k\beta^{(k)}_0 b_{2k+1}.
\]
At \(n=4^k u\), the odd sums \(S_k(u),D_k(u)\) give the stated
valuations by~\eqref{ph:scale}. The shifts \(16j_W n\) preserve both
odd parts modulo four. Hence~\eqref{ph:characters} gives
\[
                 P(n)=c_R(k)c_T(k)a_k\chi(u).
\]
At \(n=2\cdot4^k u\), the sums \(E_k(2u),O_k(2u)\) are odd.
The same two identities give the valuations of \(U,V\) and
\[
                 Q(n)=c_U(k)c_V(k)d_k\beta^{(k)}_0\chi(u).
\]
Of the sum and the difference of two odd integers, one is twice an
odd integer and the other is divisible by four. Apply this to
\(U(n)/2^k,V(n)/2^k\) to obtain the claims for \(R,T\).
For \(u=1\) the two integers are signs, since \(E_k(2)=g_k(0)\) and
\(O_k(2)=g_k(1)\). The formulas for \(P,Q\) now give the desired
comparison at every nonzero time. Each reading position is strictly
increasing, so the exceptional target signs can be chosen at zero
without affecting any other time.
\end{proof}

To recover data from the directives of \(R,T\), we need a time at
each even source depth when \(P\) must agree with the source.
By \eqref{ph:test} it suffices to find a time when \(Q(n)\ne x(n)\).
The following two times give us such a choice for every set of
target directives.

\begin{lemma}\label{ph:witness}
At phase zero, for any target directives and any \(k\ge0\), put
\(n_1=7\cdot4^k\) and \(n_2=39\cdot4^k\). Then
\[
             x(n_1)=x(n_2),\qquad Q(n_1)=-Q(n_2).
\]
In particular \(x(n)\ne Q(n)\) at one of these two times.
\end{lemma}

\begin{proof}
Write \(g=g_k\) and use \(E,O\) for its two parity sums. The quotients
at 5 and 1 agree, while those at 6 and 2 are opposite. Hence
\(g(6)g(4)=-g(2)g(0)\), so
\[
                 E(7)=g(0)+g(2)+g(4)-g(0)g(2)g(4)\in\{-2,2\}.
\]
Also \(O(7)\) is odd. Since \(32=4^2\cdot2\), applying~\eqref{ph:scale}
to \(g\) with \(h=1\) gives \(|E(32)|=|O(32)|=4\).
The quotients at \(32+i\) and \(i\) agree for \(1\le i\le6\).
Writing \(\eta=g(32)g(0)\), we obtain
\[
 \begin{aligned}
 E(39)/2 &= E(32)/2+\eta E(7)/2
                        \equiv -\eta E(7)/2\pmod4,\\
 O(39)   &= O(32)+\eta O(7)
                        \equiv \eta O(7)\pmod4 .
 \end{aligned}
\]
Thus the valuations of \(E,O\) stay at \(1,0\), respectively, while
the product of the two odd-part characters changes sign.
The fixed signed permutation \(N_k\) in~\eqref{ph:scale} preserves
this sign change. One of \(U,V\) has valuation \(k\) at both times
and the other has valuation \(k+1\) at both times. The linear terms
are divisible by \(2^{2k+4}\), so they preserve both odd parts modulo four.
Consequently the same two target directive signs enter \(Q\) at the
two times, and the products are opposite. Finally \(7\equiv39\pmod4\)
gives the equality of the source signs.
\end{proof}

\section{A finite graph that tests an infinite labeling}\label{sec:graph}

We now use the synchronized tracks to compare the labels in
\eqref{eq:queue}. The key time for step \(\ell\) is
\(n=2^{2\ell-1}\). When all phases are zero, Lemma~\ref{ph:depths}
shows that one of \(R(n),T(n)\) vanishes and the other is
\(\pm2^\ell\). Consider the two reading positions \(16cn+R(n)\)
and \(16cn+T(n)\) for a positive integer \(c\). The position
with the nonzero correction has depth \(\ell\). The other position
is \(16cn=2^{2\ell+3}c\), so choosing \(c=1,2\) reaches the two
child depths. We use 32 values of \(c\) so that the graph can
locate the relevant depths by the finite test of Lemma~\ref{lem:depth}.

The graph sees only signs. It must enforce agreement among the
different copies of each label, and it cannot recognize the indicated
times by counting. We therefore impose three rules at every step.
We will show that they force all the required comparisons and that
the extra tests at other times are consistent with every solution
of \eqref{eq:queue}.

\subsection{The tracks and the three rules}

Take the data \(\cD,H,C,d_1,\ldots,d_4\) of Lemma~\ref{lem:queue}.
Choose an injective map
\(\code\colon\cD\longrightarrow\{-1,1\}^m\) for some \(m\ge1\).
For a row \(Y=(Y_0,\ldots,Y_m)\) of signs put
\[
                         \pi(Y)=(Y_0Y_i)_{i=1}^m .
\]
We say that the row reads label \(a\) if \(\pi(Y)=\code(a)\).
Whenever a rule requires a label, the test fails if the row reads
none. The reference sign \(Y_0\) cancels any sign common to the row.

The source track emits one sign \(x(n)\) at step \(n\). The graph
stores \(r(n-1),p(n)\), computes \(r(n)=x(n)r(n-1)\) and sets
\(p(n+1)=-p(n)\). At each step define
\[
 \Delta R=r(n),\qquad \Delta T=p(n)r(n),\qquad
 \Delta U=\tfrac12(\Delta R+\Delta T),\qquad
 \Delta V=\tfrac12(\Delta R-\Delta T).
\]
Thus \(\Delta W=W(n+1)-W(n)\) for each of the four sums in
Section~\ref{sec:phase}.
Each target track emits a word and the graph observes its first sign.
All the letters, including those between observations, must form a
paperfolding sequence along an admissible path.
The following table specifies the tracks and their word lengths.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Tracks & Length at step \(n\) & Observed sign\\
\midrule
\(R\), one for each \(c,i\) & \(16c+\Delta R\) & \(Y^R_{c,i}\)\\
\(T\), one for each \(c,i\) & \(16c+\Delta T\) & \(Y^T_{c,i}\)\\
\(U\), one track & \(16+\Delta U\) & \(Y_U\)\\
\(V\), one track & \(16+\Delta V\) & \(Y_V\)\\
\bottomrule
\end{tabular}
\end{center}
Here \(1\le c\le32\) and \(0\le i\le m\). For each \(W\in\{R,T\}\),
the observed signs form a \(32\times(m+1)\) array. Write
\(Y_c^W=(Y^W_{c,0},\ldots,Y^W_{c,m})\) for row \(c\).
All lengths lie between 1 and 513. The rows share the same two
tracks \(U,V\). We put \(Q=Y_UY_V\) and impose the following rules.

\begin{enumerate}[label=\textbf{\arabic*.},leftmargin=1.8em,itemsep=6pt]
\item \textbf{Synchronize the phases.}
For every \(c,i\), require
\begin{equation}\label{eq:signrule}
                       x(n)\in\{Y^R_{c,i}Y^T_{c,i},\,Q\}.
\end{equation}

\item \textbf{Identify the labels.}
If \(x(n)\ne Q\), require the rows \(Y_c^R\) to be identical for
all \(c\), and likewise the rows \(Y_c^T\). Require the two arrays
to read the same label \(a\). At source depth \(2k\) for
\(1\le k\le4\), require \(a=d_k\). At source depth 10 require
\((d_4,a)\in H\). At other depths there is no further requirement
on \(a\).

\item \textbf{Compare the labels.}
For each \(W\in\{R,T\}\) inspect the reference column
\((Y^W_{c,0})_{1\le c\le32}\).
Skip that array if the column is constant or alternating.
Otherwise require the column to be a factor of \(X\), and use
Lemma~\ref{lem:depth} to identify its positions of depths \(0,1,2\).
These are \emph{relative depths} in the column regarded as one
paperfolding word.
For each of these depths require all rows at the indicated positions
to read one common label. Denote the three labels by \(a,b,d\),
respectively. Require row \(c=1\) of the other array to read a
label \(f\), and require
\begin{equation}\label{eq:childrule}
                          (a,b),(b,d)\in H,\qquad (f,a,b)\in C .
\end{equation}
We call \(f\) the parent label for this test.
\end{enumerate}

In rule 2 use the source window of length \(8\cdot2^{10}\) beginning
at the current step. Require it to be a factor of \(X\) and read the
depth of its first site through depth 10 by Lemma~\ref{lem:depth}.
The table tests of Section~\ref{sec:tracks} thus implement every
condition on finitely many signs. To realize them by an ordinary
finite graph, first list all possible records of the current state
signs and emitted words. Retain the windows of consecutive records
satisfying the state updates and the tests at their first record.
Make each such window an edge from its prefix to its suffix of length
one less, with the output of its first record. Overlaps impose every
test at every step. This construction makes no choice of initial
vertex.

\begin{proposition}\label{prop:simulation}
The graph has an admissible bi-infinite path if and only if
\eqref{eq:queue} has a solution.
\end{proposition}

\subsection{Extracting the labels from a path}

\begin{proof}[Proof of Proposition~\ref{prop:simulation}, forward implication]
We first obtain a common phase, then a single label at each depth.
Finally we read the labels at the child depths.

\smallskip\noindent
\emph{Centering the phases.}
Take an admissible path. Translate the time origin through integers
for which the source phase tends to zero in \(\Z_2\). By compactness
pass to a subsequence on which the translated paths, the phases and
the sign sequences centered at their new cuts converge. The limit
is admissible. The directives can be kept fixed during translation.
For each \(c,i\), rule 1 is the comparison \eqref{ph:test} with
\(j_R=j_T=c\) and \(j_U=j_V=1\). Proposition~\ref{prop:sync} forces
all target phases in the limit to be zero. We now use only positive
times on this path.

\smallskip\noindent
\emph{Agreement of the directive rows.}
Fix \(k\ge0\). At time \(n=4^ku\) with \(u\) odd, both \(R(n)\)
and \(T(n)\) have valuation \(k\) by Lemma~\ref{ph:depths}.
For either sum \(W(n)\), adding \(16cn\) preserves its valuation
and its odd part modulo four. Thus, writing \(\gamma^W_{c,i}(k)\) for
the directive sign on this track, we have
\[
         Y^W_{c,i}=\gamma^W_{c,i}(k)\,\chi\bigl(W(n)/2^k\bigr).
\]
The second factor is common to the entire array. At one of the two times
\(7\cdot4^k,39\cdot4^k\), Lemma~\ref{ph:witness} gives \(x(n)\ne Q\).
Rule 2 then applies. Equality of the rows implies that the directive
signs \(\gamma^W_{c,i}(k)\) are independent of \(c\). The two directive
rows at depth \(k\) read a common label \(a_k\), since \(\pi\) cancels
the factor \(\chi\) in each row.

We have obtained this conclusion at every depth, including depth zero.
It follows that \emph{any} row of either array whose argument has
depth \(k\) reads \(a_k\). Rule 2 at the five depths
\(2,4,6,8,10\) gives the four initial labels and the adjacency
\((a_4,a_5)\in H\). We will use only the labels with positive indices.

\smallskip\noindent
\emph{The child and adjacency relations.}
Let \(\ell\ge1\), put \(k=\ell-1\) and consider the time
\[
                      n=2\cdot4^k=2^{2\ell-1}.
\]
By Lemma~\ref{ph:depths}, one of \(R(n),T(n)\) is zero and the
other is \(\pm2^\ell\). In the array with nonzero sum, the argument
of every row therefore has depth \(\ell\). In the array with zero
sum the arguments are
\begin{equation}\label{eq:sample}
                       16cn=2^{2\ell+3}c,\qquad 1\le c\le32 .
\end{equation}
The reference directives agree across \(c\) at every depth.
Removing the first \(2\ell+3\) directive signs therefore gives a
paperfolding block indexed by \(c\). Its odd positions alternate in
sign, so the full block is neither constant nor alternating. The
relative depths detected by rule 3 are \(\nu_2(c)\), whereas the
actual depths are \(2\ell+3+\nu_2(c)\). Positions of relative
depths \(0,1,2\) read \(a_{2\ell+3},a_{2\ell+4},a_{2\ell+5}\).
Thus rule 3 tests the child relation at \(\ell\) and the two
adjacencies starting at \(2\ell+3,2\ell+4\). The first three
tests illustrate how the adjacent pairs fit together.

\begin{center}
\begin{tabular}{@{}rcrrl@{}}
\toprule
Time \(n\)& Parent depth & \multicolumn{2}{c}{Child depths}
 & Adjacent pairs of depths\\
\midrule
2 & 1 & 5 & 6 & \((5,6), (6,7)\)\\
8 & 2 & 7 & 8 & \((7,8), (8,9)\)\\
32 & 3 & 9 & 10 & \((9,10), (10,11)\)\\
\bottomrule
\end{tabular}
\end{center}

As \(\ell\) ranges over the positive integers, these adjacent pairs
cover every starting index from 5 onward.
The prescribed labels supply the first three adjacencies. Together
with the transition from 4 to 5, this proves \eqref{eq:queue}.
\end{proof}

\subsection{Realizing a labeling at every time}

\begin{proof}[Proof of Proposition~\ref{prop:simulation}, reverse implication]
Suppose \eqref{eq:queue} holds and choose an auxiliary label
\(a_0\in\cD\). Use phase zero on all tracks. Choose any source
directive, initial \(r(0)\) and parity \(h\). Let \(A_k,B_k\)
be the signs from \eqref{ph:choices}. At each depth \(k\ge0\)
use the same directive rows for every \(c\), namely
\[
 \begin{aligned}
 R&:\quad (1,\code(a_k)), & T&:\quad A_k(1,\code(a_k)),\\
 U&:\quad 1, & V&:\quad B_k .
 \end{aligned}
\]
The two rows read \(a_k\), and the componentwise products of their
entries all equal \(A_k\). At each positive time \(n\) let every
track in array \(W\) and row \(c\) emit the word starting at
\(16cn+W(n)\). Use \(c=1\) for \(U,V\). The prescribed lengths
give exactly the successive differences of these starts. We check
the rules at every positive time, including the times outside
\eqref{eq:sample}.

\smallskip\noindent
\emph{Even source depth.}
If \(\nu_2(n)=2k\), then \(Y^R_{c,i}Y^T_{c,i}=x(n)\) for all \(c,i\)
by Lemma~\ref{ph:depths}. The rows in each array agree across \(c\)
and read label \(a_k\). Rule 2, if active, holds by the initial and
adjacency constraints. Both reference columns are constant, so
rule 3 skips both arrays.

\smallskip\noindent
\emph{Odd source depth.}
If \(\nu_2(n)=2k+1\), Lemma~\ref{ph:depths} gives \(Q=x(n)\).
Rule 1 holds and rule 2 is inactive. Write \(n=2^{2k+1}u\) with
\(u\) odd. Exactly one of the two sums \(R(n),T(n)\) has valuation
\(k+1\). Its array has constant reference signs and reads the
parent label \(a_{k+1}\). Denote the remaining sum by \(Z\), and
put \(j=2k+5\). Its array has arguments
\[
                           Z+2^juc,\qquad 1\le c\le32 .
\]
The reference column now determines whether the array is tested.
If \(\nu_2(Z)<j\), these arguments all have the same valuation.
Their odd parts modulo four are constant or change by two at each step,
so rule 3 skips the array.

Otherwise write \(Z=2^j z\), allowing \(z=0\). The arguments are
\(2^j u(c+z/u)\), with \(z/u\in\Z_2\).
There is no zero argument since \(n>0\) and \(|Z|\le n\).
After dropping its first \(j\) signs, multiply the reference directive
by \(\chi(u)\). By multiplicativity of \(\chi\), this gives exactly the
observed signs at the arguments \(c+z/u\).
The reference column is a paperfolding block whose relative depths
\(0,1,2\) give the labels \(a_j,a_{j+1},a_{j+2}\).
As \(j=2(k+1)+3\), \eqref{eq:childrule} follows from \eqref{eq:queue}
at parent \(k+1\) and from the two adjacent pairs starting at \(j,j+1\).

These records give an infinite path in positive time. Center windows
of increasing radius at times tending to infinity, keeping each
window inside the path. Since the graph is finite, a subsequence
converges on every fixed window to a bi-infinite path. Each finite
block on each track occurs on the original path and so is a factor
of \(X\). Hence the limiting path is admissible.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Apply Lemma~\ref{lem:queue}, Proposition~\ref{prop:simulation} and
Proposition~\ref{prop:path} successively. If the machine runs forever,
the graph has an admissible path and the joint spectral radius is one.
If the machine halts, there is no such path and the radius is strictly
below one. The matrices are computed from finite tables and rational
operations. This reduces the halting problem to strict stability.
The search for a length with \(M_n<1\) gives the converse
computability bound.
\end{proof}

\section{A fixed pair with one affine parameter}\label{sec:line}

In the proof of Theorem~\ref{thm:main}, the machine and its input
determine the graph and hence the size of the matrix family. To prove
Theorem~\ref{thm:line}, we fix one graph for a universal machine. The
input will determine only the spacing between marked steps.

We first show how the graph reads the input from the marks. We then
construct two auxiliary matrices for which a gap between marks incurs
a loss unless its length agrees with a scalar parameter \(t\). This
gives one quadratic matrix polynomial per edge. Finally, we encode
each edge by a binary word. Its last two bits are both zeros and carry
the two affine factors of the quadratic polynomial. Thus only the
generator for the bit zero will depend on \(t\). The order of the
pair is independent of the entry tolerance. This freedom will let
us prescribe the row and column sums in four extra coordinates.

\subsection{Supplying the input to a fixed graph}

Fix a deterministic universal machine whose halting set on unary inputs
\(e\ge 0\) is complete for computably enumerable sets. The head starts on
a blank immediately to the left of the unary word. Put
\begin{equation}\label{aff:input}
       N=e+8,\qquad L=2^{2N-1}.
\end{equation}
We first give the queue of Section~\ref{sec:queue} one additional input
bit per step. The bit changes from zero to one at step \(N\).
The choice of \(L\) comes from the time \(2^{2\ell-1}\) at which the
graph tests the children of label \(a_\ell\) in \eqref{eq:sample}.
This time is a multiple of \(L\) exactly when \(\ell\ge N\).

More precisely, we use a fixed alphabet \(\cD\) of transitions,
each with a required bit \(\theta(a)\in\{0,1\}\). We seek an infinite
sequence of labels satisfying
\begin{equation}\label{aff:labels}
\begin{aligned}
 a_i&=d_i &&(1\le i\le4),\\
 (a_\ell,a_{\ell+1})&\in H,\qquad
 (a_\ell,a_{2\ell+3},a_{2\ell+4})\in C &&(\ell\ge1),\\
 \theta(a_\ell)&=\mathbf 1_{\{\ell\ge N\}} &&(\ell\ge1).
\end{aligned}
\end{equation}
The initial labels \(d_i\) and the relations \(H,C\) will be independent
of \(e\). As in Section~\ref{sec:queue}, \(H\) matches consecutive control
states and \(C\) matches the two symbols written at a step to the symbols
read at its two children.

The bit specifies which transitions are available. In particular,
the same state and front symbol may give different transitions on
the two bits. Start with four copies of a dummy symbol \(D\).
On bit zero the initial state reads \(D\), appends \(DD\), and stays in
that state. Take this transition for all four initial labels.
By the time the bit changes to one, the queue has grown by \(N-1\)
symbols and contains \(N+3\) copies of \(D\).
All remaining transitions require bit one. Let \(E\) be the
disposable symbol of the counter simulation and let \(I,J\) be fresh
symbols. The following operations initialize three counters.
\begin{enumerate}
\item Read the first \(D\) and append \(IJ\). For every remaining \(D\)
      append \(X_1 E\). When \(I\) reaches the front, the queue is
      \(IJ(X_1 E)^{N+2}\).
\item Read \(I,J\) and append \(\#_2\#_3\) and \(\%\#_1\), respectively.
      Until \(\#_2\) reaches the front, copy each symbol read and
      append an \(E\) after its copy.
\item Read \(\#_2,\#_3,\%\) in order, appending each followed by \(E\).
      Enter the counter simulation.
\end{enumerate}
Erasing the disposable symbols leaves
\[
                   \#_1 X_1^{N+2}\#_2\#_3\%.
\]
Each scan terminates at a symbol already present when the scan begins.
The control is finite and independent of \(N\).

The first counter now contains \(N+2=e+10\). A fixed program subtracts
ten, then decrements the first counter to zero, pushing one unary symbol
onto the stack encoded by the second counter at each decrement.
The third counter supplies the scratch space for these pushes.
The two stacks now represent the empty left tape and the unary right
tape. The simulation of Section~\ref{sec:queue} can therefore start the
universal machine on input \(e\). Throughout the initialization and the
simulation each step reads one symbol and writes two. The queue has
length \(\ell+3\) just before step \(\ell\), so the two writes are read
at \(2\ell+3\) and \(2\ell+4\). The induction on queue contents in
Section~\ref{sec:queue} shows that \eqref{aff:labels} has a solution
exactly when the machine runs forever on \(e\).

Use the graph of Section~\ref{sec:graph} with these fixed data. Keep
the state signs \(r(n-1),p(n)\) and all the original rules. Give each
edge an additional bit \(z(n)\) and call a step with \(z(n)=1\) a
\emph{mark}. Impose two further conditions.
\begin{enumerate}
\item The source signs \(x(n)\) at any four consecutive marks form a
      word that is neither constant nor alternating.
\item Whenever rule~3 tests an array, require \(\theta(f)=z(n)\) for
      the parent label \(f\) read from the other array.
\end{enumerate}
The first test stores the previous three sampled signs. It will fix
the residue class of the marks once the source phase is zero.
The second test supplies the input bit using the labels already read
by rule~3. Thus the enlarged graph \(\mathcal G\) is fixed. We say
that the marks have \emph{spacing \(L\)} if their positions form one
full residue class modulo \(L\).

\begin{lemma}\label{aff:graph}
The graph \(\mathcal G\) has an admissible bi-infinite path with marks
of spacing \(L\) if and only if the universal machine runs forever on
input \(e\).
\end{lemma}

\begin{proof}
Given such a path, pass to a limit of translates with source phase
tending to zero as in Section~\ref{sec:graph}. The spacing persists
because the mark sequences of spacing \(L\) form a finite shift orbit.
At source phase zero the marks must lie at the multiples of \(L\).
Indeed, if their residue is \(a\) with \(0<a<L\), all the arguments
\(a+Lj\) have depth \(\nu_2(a)\). Their odd parts advance by
\(2^{2N-1-\nu_2(a)}\), which is zero or two modulo four. The sampled signs
would be constant or alternating. At residue zero, \(x(Lj)\) is a
paperfolding sequence with the first \(2N-1\) directive signs removed.
Every four consecutive samples include two odd values of \(j\) at
distance two. Their signs are opposite by \eqref{eq:paperfolding},
which rules out both forbidden patterns.

The original rules recover all the labels in \eqref{aff:labels} with
the prescribed initial, adjacency and child constraints. For every
\(\ell\ge1\), rule~3 applies at time
\[
                     n=2\cdot4^{\ell-1}=2^{2\ell-1}
\]
with parent \(f=a_\ell\). At this time \(L\mid n\) exactly when
\(\ell\ge N\). The second additional test therefore gives the bit
condition in \eqref{aff:labels}.

Conversely, given a solution of \eqref{aff:labels}, use the construction
for positive times in Section~\ref{sec:graph} and mark the multiples
of \(L\). The sampled signs pass the first test. Whenever rule~3
applies, the time has depth \(2k+1\) and the parent is \(a_{k+1}\).
Thus even away from the indicated powers of two, \(L\mid n\) if and
only if \(k+1\ge N\), as required by the second test. A limit of
translates gives the desired bi-infinite path.
\end{proof}

\subsection{Selecting the spacing by a quadratic matrix family}

Between marks of spacing \(L\) there are \(L-1\) unmarked steps.
We want a matrix product to distinguish this gap from every other
gap, while keeping the matrix order fixed. We use a rank-one matrix
for a mark. It reduces the effect of the intervening steps to a
single scalar, which we can arrange to equal one at just one gap.

For an integer \(s\ge1\), put \(\beta=4^{-s}\). We will choose \(s\)
once, independently of \(e\). For \(0\le t\le1\), define
\[
 q=1-\beta t^2,\qquad
 G=\begin{pmatrix}1&q\\0&q\end{pmatrix},\qquad
 M_0(t)=\operatorname{diag}(q,\beta G,\beta^2 G),\qquad
 M_1(t)=uv^\top ,
\]
where
\[
\begin{aligned}
 u&=(1,\sqrt\beta,\sqrt\beta,\sqrt\beta,\sqrt\beta)^\top,\\
 v&=(q,2t\beta^{3/2},0,-\beta^{5/2},0)^\top .
\end{aligned}
\]
Use \(M_0(t)\) at an unmarked step and \(M_1(t)\) at a mark.
Since \(\sqrt\beta=2^{-s}\), both matrices have entries in \(\Q[t]\)
of degree at most two. In any
order \(r\) write \(\Pi_r\) for the projection onto the first coordinate.
As \(\beta\downarrow0\), the constant coefficient of each matrix tends
to \(\Pi_5\) and the other coefficients tend to zero.

Between two successive marks separated by \(m\) unmarked steps, the
rank-one factor gives
\[
           M_1 M_0^m M_1=g_m(t)M_1,\qquad
           g_m(t)=v^\top M_0^m u .
\]
The first coordinate of \(G^m(1,1)^\top\) is
\(S_m=\sum_{j=0}^m q^j\). Using
\(1-q^{m+1}=(1-q)S_m=\beta t^2S_m\), we obtain
\begin{equation}\label{aff:gain}
\begin{aligned}
 g_m(t)&=q^{m+1}+\beta(2t\beta^{m+1}-\beta^{2m+2})S_m\\
       &=1-\beta(t-\beta^{m+1})^2 S_m .
\end{aligned}
\end{equation}
In particular, \(g_m(t)\le1\), with equality exactly when
\(t=\beta^{m+1}\). The first line gives positivity if
\(2t\ge\beta^{m+1}\). Otherwise the loss in the second line is at most
\((m+1)\beta^{2m+3}<1\).

The powers of \(M_0(t)\) are uniformly bounded for \(0\le t\le1\),
since \(q\le1\) and \((m+1)\beta^m\) is bounded. Every product with
at least one mark has the form
\begin{equation}\label{aff:gaps}
           \left(\prod_i g_{m_i}(t)\right) M_0^a M_1 M_0^b ,
\end{equation}
where \(a,b\) are the lengths of the unmarked end runs and \(m_i\)
count the unmarked steps in the successive internal gaps. This proves
uniform boundedness of all products. For fixed \(t>0\), \(M_0^m\to0\)
and \(g_m(t)\to0\).

We now encode the input \(e\) by setting
\begin{equation}\label{aff:address}
                            t_e=\beta^L .
\end{equation}
At this parameter, the gain in \eqref{aff:gain} is one precisely
for \(m=L-1\). We need two consequences of this identity.

First, every finite segment of a marking of spacing \(L\) has product
norm bounded below by a common positive constant. In \eqref{aff:gaps}, every
\(m_i=L-1\), so the scalar is one. There are only finitely many
possibilities for \(a,b<L\) and each end product is nonzero since
\(M_0\) is invertible. Segments without marks have length less than \(L\).

Second, suppose a sequence of words of increasing length has product
norms bounded away from zero at \(t_e\). All sufficiently long words
contain marks. Decay of the powers of \(M_0\) bounds both end lengths
in \eqref{aff:gaps}. The number of indices with \(m_i\ne L-1\) is
bounded, since
\[
                \sup_{m\ne L-1}g_m(t_e)<1
\]
by \eqref{aff:gain} and convergence to zero. The same convergence
bounds the lengths of all these exceptional gaps. These bounds may
depend on \(e\) and on the positive lower bound for the norms.

\subsection{A polynomial matrix for each edge}

The binary encoding below requires every edge matrix to be close to
the same projection. The matrix units in \eqref{eq:edge} depend on
the endpoints of an edge. We replace them by rank-one factors close
to a common projection. Each time two successive edges fail to meet,
their product picks up a fixed scalar less than one.

For a vertex \(v\) let \(e_v\) be its coordinate vector and use one
extra coordinate, listed first, with vector \(e_0\). For a small
rational \(0<\eta<1\), assign to an edge from \(v\) to \(w\) the
vertex factor
\[
       J_{vw}=(e_0+\eta e_v)\big((1-\eta^2)e_0+\eta e_w\big)^\top .
\]
In the product \(J_{vw}J_{v'w'}\), the inner product of the two
middle vectors is \(1-\eta^2+\eta^2\mathbf 1_{\{w=v'\}}\).
Thus \(p\) mismatched junctions contribute the factor
\((1-\eta^2)^p\). The remaining outer product depends only on the
two endpoints. Its norm is bounded above and away from zero.

Use the rational pair \(A_\pm(\lambda)\) of
Proposition~\ref{prop:clock} in coordinates in which both letters tend
to the first-coordinate projection as \(\lambda\downarrow0\). A fixed
simultaneous similarity changes product norms by at most a constant
factor in either direction. For each edge \(i\) from \(v\) to \(w\)
with mark bit \(z_i\) and physical words \(w_{i,j}\), define
\begin{equation}\label{aff:edge}
       B_i(t)=J_{vw}\otimes M_{z_i}(t)
                   \otimes\bigotimes_j A_{w_{i,j}}(\lambda).
\end{equation}
The order \(r\) and the number of letters in
\(\mathcal P(t)=\{B_i(t)\}_i\) are fixed. The graph has edges by
Lemma~\ref{aff:graph}, since some inputs give infinite computations.
Every physical word is nonempty and the list of these words is finite.
Thus in
\[
                  B_i(t)=B_{i,0}+tB_{i,1}+t^2 B_{i,2}
\]
we can make the three norms
\(\|B_{i,0}-\Pi_r\|_\infty,\|B_{i,1}\|_\infty,\|B_{i,2}\|_\infty\)
arbitrarily small for all \(i\) by decreasing \(\eta,\beta,\lambda\).

\begin{proposition}\label{aff:edge-radius}
For every \(0\le t\le1\), \(\jsr(\mathcal P(t))\le1\) and every
nonempty product is Schur. Moreover,
\[
       \jsr(\mathcal P(t_e))=1
       \quad\Longleftrightarrow\quad
       \text{the universal machine runs forever on \(e\)} .
\]
\end{proposition}

\begin{proof}
The vertex and mark factors have bounded products. The same holds
for each physical track by Proposition~\ref{prop:clock}, even across
mismatched junctions. The maximum absolute row-sum norm multiplies
on tensor products, so all products are bounded and the joint
spectral radius is at most one.
Each of the resulting tensor factors has spectral radius at most
one by boundedness of its powers, and each physical product has
spectral radius strictly below one. The tensor product is therefore
Schur.

Suppose first that the machine runs forever on \(e\). Take the path
in Lemma~\ref{aff:graph}. On every finite segment the vertex factors
match and all internal gaps have gain one. The norm on each physical
track is bounded below by Proposition~\ref{prop:clock}(2), since its
word is a factor of \(X\). Thus the norms in \eqref{aff:edge} have
a positive lower bound independent of the segment length. Taking
roots gives \(\jsr(\mathcal P(t_e))=1\).

Conversely, suppose \(\jsr(\mathcal P(t_e))=1\). At every length
there is a word with product norm at least one. Along these words the
vertex, mark and physical products each have a positive lower norm
bound, since the remaining factors are uniformly bounded.

We show that each sufficiently long word contains a long path with
the prescribed spacing. To make this precise, consider the auxiliary
graph obtained by adjoining a counter modulo \(L\) to \(\mathcal G\).
At each step the counter advances by one, and a mark is required
exactly when its value before the step is zero. The auxiliary graph
depends on \(e\) and appears only in this proof.

The vertex bound permits only a bounded number of mismatches. Cut at
these junctions. Discard the unmarked end runs and cut out the
interiors of the exceptional gaps described after \eqref{aff:address}.
For an exceptional gap of length zero, cut between the two marks.
The number of pieces and the number of discarded letters are both
bounded. Each piece is a path with \(L-1\) unmarked steps between
successive marks and fewer than \(L\) unmarked steps at either end.
Even a piece without a mark has length less than \(L\). Hence each
piece lifts to the auxiliary graph for a suitable initial counter
value.

There are such pieces of unbounded length. Their physical products
have norms bounded away from zero by submultiplicativity, since the
physical products of the prefix and suffix outside each piece are
uniformly bounded. Apply the construction of
Proposition~\ref{prop:path} to the auxiliary graph with the same
\(\lambda\) as in \eqref{aff:edge}. On our pieces the matrix units in
\eqref{eq:edge} have norm one, and the physical products change only
by a fixed similarity. Thus this auxiliary matrix family has joint
spectral radius one. Proposition~\ref{prop:path} now gives an admissible
bi-infinite path with marks of spacing \(L\). By Lemma~\ref{aff:graph}
the machine runs forever.
\end{proof}

\subsection{Encoding the edge matrices by two positive generators}

We give the encoding for a general finite family of quadratic matrix
polynomials near \(\Pi_r\). Each original letter will correspond to
a code of length \(h\), so its growth rate per bit is the \(h\)-th
root of its growth rate per letter. The main issue is to control
binary words that do not consist of complete codes. They too are
allowed under unrestricted switching.

\begin{lemma}\label{aff:encoding}
Fix \(r,m\ge1\) and \(0<\eps<1\). There are integers \(d,h\ge1\)
and a tolerance \(\delta>0\) with the following property. Suppose
\(\mathcal P(t)=\{B_i(t)\}_{i=1}^m\), where
\[
 B_i(t)=B_{i,0}+tB_{i,1}+t^2B_{i,2},\qquad B_{i,j}\in\Q^{r\times r},
\]
and
\[
 \max_i\max\big\{\|B_{i,0}-\Pi_r\|_\infty,\|B_{i,1}\|_\infty,
                              \|B_{i,2}\|_\infty\big\}<\delta.
\]
There exist two matrices \(D_1,D_0(t)\) of order \(d\), the first
constant and the second affine, with rational coefficients. For
\(0\le t\le1\) all their entries lie in
\(((1-\eps)/d,(1+\eps)/d)\), and
\begin{equation}\label{aff:root}
              \jsr\big(\{D_1,D_0(t)\}\big)=\jsr(\mathcal P(t))^{1/h}.
\end{equation}
At each \(t\), if every nonempty product of the \(B_i(t)\) is Schur,
then every nonempty product of \(D_1,D_0(t)\) is Schur.
\end{lemma}

\begin{proof}
We assign matrix weights to the positions of a binary sequence.
The weights of a complete code multiply to the corresponding letter
with an extra zero block. A position outside all codes incurs a loss.
We first realize these local weights by two matrices and make both
matrices positive by a common similarity. We then compare their
products on periodic sequences.

\smallskip\noindent
\emph{Affine factors and bit weights.}
For small positive rationals \(u,\omega\) put
\(P=\operatorname{diag}(1,u,\ldots,u)\) in order \(r\). In order \(2r\)
define
\[
 F_i(t)=
 \begin{pmatrix}
    (B_{i,0}+tB_{i,1})P^{-1}&tB_{i,2}/\omega\\
    0&0
 \end{pmatrix},
 \qquad
 G(t)=
 \begin{pmatrix}P&0\\ \omega t I_r&0\end{pmatrix}.
\]
Then \(F_i(t)G(t)=\widetilde B_i(t)=\operatorname{diag}(B_i(t),0)\).
Both factors can be made uniformly as close to \(\Pi_{2r}\) as desired.
First choose \(u,\omega\) small for \(G\). With these choices fixed,
the bounds on the coefficients imply \(F_i(t)\to \Pi_{2r}\) uniformly
as \(\delta\downarrow0\), since \(\Pi_rP^{-1}=\Pi_r\).

Set \(h=m+5\) and give letter \(i\) the binary code
\[
       110\,\underbrace{0^{i-1}1\,0^{m-i}}_{m\ \mathrm{bits}}\,00,
           \qquad 1\le i\le m .
\]
The position of the single one in the middle block identifies the
letter. The only occurrence of \(11\) in the code is at its start.
Since the last bit is zero, a second code cannot begin at that bit
either. Thus two distinct occurrences cannot overlap, even across
the end of a period.

Let \(P'=\operatorname{diag}(1,u',\ldots,u')\) in order \(2r\), with
\(0<u'<1\) rational. On a bi-infinite bit sequence, give the successive
positions of each occurrence of code \(i\) the weights
\begin{equation}\label{aff:weights}
       \underbrace{P',\ldots,P'}_{h-2\ \mathrm{positions}},\qquad
       (P')^{-(h-2)}F_i(t),\qquad G(t).
\end{equation}
Their product in the displayed order is \(\widetilde B_i(t)\).
Both affine weights occur on zeros. Give every position outside all
code occurrences the weight \((1-\gamma)\Pi_{2r}\), with \(0<\gamma<1\)
rational. For any prescribed tolerance, first take \(u',\gamma\)
small. Then require \(F_i,G\) sufficiently close to \(\Pi_{2r}\) to
put all weights within that tolerance, using
\((P')^{-(h-2)}\Pi_{2r}=\Pi_{2r}\).

\smallskip\noindent
\emph{Window matrices.}
At a given position we must decide whether a code covers it and,
if so, find both the letter and the position within the code.
Use as states the \(2^{2h}\) windows of \(h\) past bits and \(h\)
future bits, the first future bit being the current bit. Each window
has two outgoing edges, obtained by shifting it one place to the left
and appending either bit. Both edges carry the current bit as label
and the weight of the current position. This weight is determined by
the window, which contains every possible code through that position.
Let \(T_b\), \(b=0,1\), be the two block matrices with these weights,
using source rows and target columns. Their common order is
\(d=2^{2h}\cdot 2r\). Only \(T_0\) depends on \(t\), and this dependence
is affine because both variable weights in \eqref{aff:weights} occur
on the final zeros.

\smallskip\noindent
\emph{A common basis for the two generators.}
The window matrices have many zero blocks. To obtain strict positivity,
we first bring both matrices close to \(\Pi_d\). We then conjugate
\(\Pi_d\) to the averaging projection.

First replace every weight by \(\Pi_{2r}\),
giving \(M_b'\otimes \Pi_{2r}\) with \(M_b'\) the unweighted adjacency
matrix for bit \(b\). View \(M_b'\) as acting on functions of the window.
The subspace \(\mathcal F\) of functions of the future alone is invariant.
On the future bits \(y_1,\ldots,y_h\) the restriction acts by
\[
 (M_b' f)(y_1,\ldots,y_h)
     =\mathbf 1_{\{y_1=b\}}\sum_{a=0}^1 f(y_2,\ldots,y_h,a).
\]
In the coordinate basis of future words this is the transpose of
\[
             g(y_1,\ldots,y_h)\longmapsto g(b,y_1,\ldots,y_{h-1}).
\]
Both of the latter operators fix constants and send functions of the
first \(j\ge1\) bits to functions of the first \(j-1\) bits. Choose
a rational basis adapted to these nested spaces, beginning with the
constant one. Multiply the basis vectors added at level \(j\) by
\(\sigma^j\). As the positive rational \(\sigma\) tends to zero, both
operators tend in this basis to the first-coordinate projection.
Their transposes have the same limit in the dual basis.

To extend this basis to all windows, set \(\mathcal F_0=\mathcal F\)
and let \(\mathcal F_j\) consist of the functions sent into
\(\mathcal F\) by every product of \(j\) matrices \(M_b'\).
These spaces are increasing by invariance, and
\(M_b'\mathcal F_j\subseteq\mathcal F_{j-1}\) for \(j\ge1\).
After \(h\) shifts the original past has disappeared and all \(h\)
label tests have used only the original future. Thus \(\mathcal F_h\)
is the full space. After fixing the basis of \(\mathcal F\), extend
it along this filtration using rational vectors. Scaling the new
vectors at level \(j\) by \(\tau^j\) makes their image columns
arbitrarily small for both matrices as \(\tau\downarrow0\).
This gives a common rational basis in which the two unweighted
matrices are arbitrarily close to the first-coordinate projection.

Tensor this change of basis with the identity in order \(2r\).
The two matrices with constant weights are now arbitrarily close
to \(\Pi_d\). In any order \(a\), let \(S_a\) have columns
\(\mathbf 1,e_2-e_1,\ldots,e_a-e_1\). The first row of \(S_a^{-1}\)
is \(\mathbf 1^\top/a\), so
\[
                     S_a \Pi_a S_a^{-1}=\mathbf1\mathbf1^\top/a .
\]
Conjugate in order \(d\) by \(S_d\). Choose the basis scales so that
the two matrices with constant weights have entries within
\(\eps/(2d)\) of \(1/d\). For this fixed similarity the required
entry bounds persist whenever the weights are sufficiently close
to \(\Pi_{2r}\). Indeed the perturbation before similarity has norm at
most twice the largest perturbation of a weight. Denote the two
transformed matrices with the actual weights by \(D_1,D_0(t)\).

\smallskip\noindent
\emph{Products on periodic bit sequences.}
Fix \(t\in[0,1]\) and suppress it in the notation. Write \(D_w,T_w\)
for the products of the transformed and original window matrices
along a bit word \(w\). Each block of \(T_w\) sums the weight products
of walks with specified endpoints and labels \(w\). Only closed walks
contribute to the trace of \(T_w\).

Each nonempty \(w\) labels exactly one closed walk with a specified
time origin. Indeed, repeating such a walk in both directions forces
every bit of every window to agree with the periodic sequence
\(w^\infty\). Conversely, the windows of this sequence give the
required walk. Let \(P_w\) be the product of its weights.
The closed walk for \(w^j\) repeats this walk \(j\) times. Thus
\[
       \operatorname{tr}(D_w^j)=\operatorname{tr}(T_w^j)
                            =\operatorname{tr}(P_w^j)\qquad(j\ge1).
\]
The traces give the power sums of the eigenvalues. Pad \(P_w\)
by a zero block to order \(d\). By Newton's identities this padded
matrix has the same characteristic polynomial as \(D_w\). In particular
\(\rho(D_w)=\rho(P_w)\).

If every position of \(w^\infty\) is covered by a code, the code
starts form an arithmetic progression of difference \(h\), invariant
under translation by \(|w|\). Hence \(h\mid |w|\). After a cyclic
rotation, which preserves the spectral radius, \eqref{aff:weights}
expresses \(P_w\) as a product of \(|w|/h\) padded letters.
Conversely, concatenating the codes for any product of original
letters gives a covered periodic word with the same spectral radius.

\smallskip\noindent
\emph{Loss at uncovered positions.}
Each uncovered position inserts a rank-one projection, multiplied
by \(1-\gamma\), between two runs of complete codes. We must show
that the loss from this factor dominates any gain from joining the
runs. We compare the scalar contributed by each run to its spectral
radius.

Fix \(0<a<1\) so small that
\begin{equation}\label{aff:loss}
             (1-\gamma)\frac{1+a}{1-a}<1-a .
\end{equation}
By taking \(\delta\) smaller if necessary, every entry of
\(H_i=S_{2r}\widetilde B_i S_{2r}^{-1}\) lies between
\((1-a)/(2r)\) and \((1+a)/(2r)\), uniformly in \(t\).
Write \(R=\jsr(\mathcal P)\), also the joint radius of the \(H_i\).
Their minimum row sums give \(R\ge1-a\).
For any run \(v\) of \(k\) complete codes we have
\begin{equation}\label{aff:scalar}
 e_1^\top\widetilde B_v e_1
       =\frac{\mathbf1^\top H_v\mathbf1}{2r}
       \le \frac{1+a}{1-a}\rho(H_v)
       \le \frac{1+a}{1-a}R^k .
\end{equation}
The fraction \(\mathbf1^\top H_v\mathbf1/(2r)\) is the average row sum
of \(H_v\). For a nonempty run, the entry bounds on the leftmost
letter imply that the largest row sum is at most
\((1+a)/(1-a)\) times the smallest. The smallest
row sum is at most \(\rho(H_v)\), and repetition of \(v\) gives
\(\rho(H_v)\le R^k\). The bound also holds for the empty run, with
product the identity.

Suppose one period has \(s'>0\) uncovered positions and \(k\)
complete codes. Rotate to an uncovered position. No code crosses
this cut, so \(|w|=s'+hk\). Let \(v_1,\ldots,v_{s'}\) be the runs of
complete codes after the successive uncovered positions, allowing
empty runs. Since \(\Pi_{2r}=e_1 e_1^\top\), the product \(P_w\)
has rank at most one. Its only possible nonzero eigenvalue is its
trace, which equals
\[
    (1-\gamma)^{s'}\prod_{j=1}^{s'} e_1^\top\widetilde B_{v_j}e_1 .
\]
The factors are positive by the row-sum formula in \eqref{aff:scalar}.
Consequently
\[
        \rho(D_w)\le
        \left((1-\gamma)\frac{1+a}{1-a}\right)^{s'}R^k
               <R^{(s'+hk)/h}.
\]
The strict inequality follows from \eqref{aff:loss} and
\(1-a\le R^{1/h}\).

\smallskip\noindent
\emph{Joint spectral radius and Schur products.}
For any finite family of strictly positive matrices, the joint
radius is the supremum of the normalized spectral radii of its
nonempty products. Indeed, the same leftmost-letter argument bounds
the norm of each product by a fixed multiple of its spectral radius.
Taking roots proves one inequality, and repeating each product gives
the other. Apply this fact to the \(H_i\) and to \(D_1,D_0\).
The normalized spectral radii of the covered words have supremum
\(R^{1/h}\). Each uncovered word has strictly smaller rate. This
proves \eqref{aff:root}. If all original products
are Schur, then \(R\le1\) by the same supremum formula, and the two
cases show that every nonempty binary product is Schur.

All choices are uniform in \(t\). In order, we fix the codes and the
rational basis scales, then \(\gamma,u'\), then \(a,u,\omega\), and
finally the tolerance \(\delta\). The construction uses only rational
linear algebra and strict bounds that can be met by taking sufficiently
small positive rational parameters.
\end{proof}

\begin{proposition}\label{prop:one-order}
There is an order \(n_*\) such that for every rational \(0<\tau<1\)
there is a line of the form \(\mathcal B(t)\) in
Theorem~\ref{thm:line} of order \(n_*\) with each entry within
\(\tau/n_*\) of \(1/n_*\) for \(0\le t\le1\).
Throughout the interval every nonempty product is Schur and the
joint spectral radius is at most one. Strict stability is complete
for computably enumerable problems on the positive dyadics in the
interval.
\end{proposition}

\begin{proof}
The graph in Lemma~\ref{aff:graph} fixes the number \(m\) of edges
and the order \(r\) in \eqref{aff:edge}. The construction in
Lemma~\ref{aff:encoding} uses
\[
                  h=m+5,\qquad n_*=2^{2h}\cdot 2r .
\]
Neither number depends on the tolerance. Now apply that lemma with
relative entry tolerance \(\tau\). Choose the rational parameters
\(\eta,\lambda\) and the dyadic \(\beta=4^{-s}\) so that the
coefficient bounds hold. These choices precede the input \(e\).
Set
\[
                 X_0=D_1,\qquad X_1=D_0(0),\qquad X_2=D_0(1).
\]
Thus \(D_0(t)=(1-t)X_1+tX_2\). The lemma and
Proposition~\ref{aff:edge-radius} give the entry bounds, the joint
radius bound and the Schur property on the full interval \(0\le t\le1\).

By \eqref{aff:input} and \eqref{aff:address} the map
\[
                         e\longmapsto t_e=\beta^{\,2^{2(e+8)-1}}
\]
is computable and takes positive dyadic values. At \(t_e\) the pair
is strictly stable exactly when the universal machine halts on \(e\).
Conversely, on dyadic inputs one can enumerate the lengths at which
all product norms are less than one, using rational arithmetic.
The existence of such a length is equivalent to strict stability.
This proves completeness under computable many-one reductions.
\end{proof}

\subsection{Changing the order while preserving the joint spectral radius}
\label{sec:padding}

We now pass from the order \(n_*\) in Proposition~\ref{prop:one-order}
to every sufficiently large order. We will use the following observation
twice. In the second application, four new coordinates will let us
control the row and column sums separately.

\begin{lemma}\label{lem:through}
Let \(A_b\) and \(B_b\) be two finite families, indexed by the same
nonempty set, of orders \(n\) and \(d\), respectively. Suppose
\(P\in\R^{d\times n}\) and \(Q\in\R^{n\times d}\) satisfy
\[
       QP=I_n,\qquad QB_bP=A_b,\qquad B_bPQB_c=B_bB_c
                         \quad\text{for all } b,c .
\]
The families have the same joint spectral radius. If every nonempty
product of the \(A_b\) is Schur, the same holds for the \(B_b\).
\end{lemma}

\begin{proof}
We can insert \(PQ\) at any junction between two letters of a
product of the \(B_b\). Inserting it at every junction gives
\[
              QB_wP=A_w,\qquad B_{bwc}=B_bP A_w Q B_c .
\]
Both formulas include the empty middle word. Thus the maximum norm
at length \(k\) for the \(A_b\) is bounded by a constant times the
maximum at length \(k\) for the \(B_b\). The second identity bounds
the latter maximum at length \(k+2\) by a constant times the former
at length \(k\). Taking roots gives equality of the joint radii.
For any nonempty \(w\), insert \(PQ\) between successive copies
of \(w\) to obtain \(B_w^{k+2}=B_wP A_w^k Q B_w\).
Thus \(A_w^k\to0\) implies \(B_w^k\to0\), as required.
\end{proof}

Write \(\mathbf1_n\) for the column of \(n\) ones and
\(\mu_n=\mathbf1_n^\top/n\), so \(J_n=\mathbf1_n\mu_n\).
To enlarge a family from order \(n\) to order \(d\ge n\), let
\(P\) append \(d-n\) copies of the mean to each vector. For
\(y\in\R^d\), let \(y'\) consist of its first \(n\) coordinates and put
\[
             Qy=y'+\mathbf1_n(\mu_d y-\mu_n y').
\]
Appending copies of the mean leaves the mean unchanged, so \(QP=I_n\).
Also \(P\mathbf1_n=\mathbf1_d\) and \(\mu_n Q=\mu_d\).
The map \(A\mapsto PAQ\) sends \(J_n\) to \(J_d\) and satisfies
Lemma~\ref{lem:through}. It is rational and linear. For any target
tolerance at order \(d\), continuity gives a sufficiently small
positive rational tolerance at order \(n\). Hence
Proposition~\ref{prop:one-order} holds at every order \(n\ge n_*\).

\subsection{Prescribing the row and column sums}\label{sec:margins}

Fix \(d=n+4\) with \(n\ge n_*\). We use the first two new
coordinates for the exceptional rows and the last two for the
exceptional columns. Define a column \(u\) and a row \(v\) by
\[
 u=\mathbf1_d+\alpha(e_{n+1}-e_{n+2}),\qquad
 v=\frac1d\bigl(\mathbf1_d+\alpha(e_{n+3}-e_{n+4})\bigr)^\top .
\]
The rank-one matrix \(uv\) has the required sums. Moreover \(vu=1\)
because the two pairs of indices are disjoint. We will add a
perturbation with all row and column sums zero.

For \(A\) of order \(n\), put
\begin{equation}\label{eq:margin-lift}
             F(A)=uv+P(A-J_n)Q .
\end{equation}
The new matrices \(P,Q\) will satisfy
\begin{equation}\label{eq:margin-relations}
 QP=I_n,\qquad Qu=\mathbf1_n,\qquad vP=\mu_n,\qquad
 Q\mathbf1_d=0,\qquad \mathbf1_d^\top P=0 .
\end{equation}
To see how to choose them, start with \(I_n\) in the top block of
\(P\) and the left block of \(Q\). Add nonzero rows to \(P\) only
in the last two positions and nonzero columns to \(Q\) only in
the preceding two. Then \(QP=I_n\) automatically. The other conditions
specify the sum and difference of the two added rows and of the two
added columns. Explicitly, take
\[
 P=\begin{pmatrix}
 I_n\\0\\0\\
 (-\frac12+\frac{d}{2\alpha n})\mathbf1_n^\top\\
 (-\frac12-\frac{d}{2\alpha n})\mathbf1_n^\top
 \end{pmatrix},
 \qquad
 Q^\top=\begin{pmatrix}
 I_n\\
 (-\frac12+\frac{1}{2\alpha})\mathbf1_n^\top\\
 (-\frac12-\frac{1}{2\alpha})\mathbf1_n^\top\\
 0\\0
 \end{pmatrix}.
\]
These rational matrices satisfy \eqref{eq:margin-relations} by
multiplication. In particular, \(F(A)\mathbf1_d=u\) and
\(\mathbf1_d^\top F(A)=dv\) for every \(A\).

To verify Lemma~\ref{lem:through}, first observe that
\[
 QF(A)P=\mathbf1_n\mu_n+(A-J_n)=A.
\]
The columns of \(F(B)\) lie in the span of \(u\) and the columns
of \(P\). The projection \(PQ\) fixes the latter. On \(u\) the
difference \(u-PQu=u-P\mathbf1_n\) is killed by both \(v\) and
\(Q\), hence by \(F(A)\). It follows that
\(F(A)PQF(B)=F(A)F(B)\). The map \(F\) therefore preserves the joint
spectral radius and carries families with all nonempty products
Schur to families with the same property.

\begin{proof}[Proof of Theorem~\ref{thm:line}]
Take \(d_0=n_*+4\). Given \(d\ge d_0\), \(\eps\) and \(\alpha\)
as in the theorem, put \(n=d-4\) and \(\eps_*=\min\{\eps,1/2\}\).
Then \(\alpha\le\eps_*/8\). Each entry of \(uv\) lies between
\((1-\alpha)^2/d\) and \((1+\alpha)^2/d\), so its distance
from \(1/d\) is at most \(\eps_*/(2d)\).

Fix \(P,Q\) as above. Choose a positive rational \(\tau<1\) so small that
\(\|P\|_\infty\|Q\|_\infty\tau<\eps_*/(2d)\).
Apply Proposition~\ref{prop:one-order} at order \(n\), using
Section~\ref{sec:padding}. Each generator \(A\) on the resulting
line satisfies \(\|A-J_n\|_\infty<\tau\). Thus the second term in
\eqref{eq:margin-lift} has every entry smaller than \(\eps_*/(2d)\)
in absolute value. The map \(F\) is rational affine, so applying it
to the three endpoint matrices gives the required line
\(\mathcal B(t)\), with the same parameter and the same decision
problem. Lemma~\ref{lem:through} preserves all spectral conclusions.

Finally write a product of length \(m\ge1\) as \(W=BR\),
with first letter \(B\). Since \(R\mathbf1\) is nonnegative,
the entry bounds on \(B\) give
\[
  \max_i(W\mathbf 1)_i \le C\min_i(W\mathbf 1)_i,\qquad
  C=\frac{1+\eps_*}{1-\eps_*}\le3 .
\]
The smallest row sum is at most \(\rho(W)\), as one sees by iterating
\(W\) on \(\mathbf 1\). Repeating the product gives
\(\rho(W)\le\jsr(\mathcal B(t))^m\). Taking the maximum over all
products of length \(m\) yields
\begin{equation}\label{eq:finite-bound}
  M_m(\mathcal B(t))\le C\jsr(\mathcal B(t))^m\le3 .
\end{equation}
The empty product has norm one.
\end{proof}

\section{The sign test and the limits of finite searches}\label{sec:consequences}

\subsection{When all row or column sums are at most one}

If all row sums of each strictly positive generator are at most one,
a simple test decides strict stability. A generator with all row sums
equal to one fixes \(\mathbf1\). Otherwise every generator \(B\)
has \(B\mathbf1\le\mathbf1\) with a strict inequality somewhere.
For every generator \(A\), positivity gives
\(AB\mathbf1<A\mathbf1\le\mathbf1\) in every coordinate. Hence
\(M_2<1\). The same test applies to column sums by transposition.

\subsection{When the exceptional indices overlap}

The prescribed row sums determine which coordinates of \(A\mathbf1\)
are high and low. The prescribed column sums determine how this
imbalance changes the mean at the next step. In the setting of
Proposition~\ref{prop:overlap}, one averaging step is accurate enough
to preserve the sign of this change along every switching signal.

\begin{proof}[Proof of Proposition~\ref{prop:overlap}]
Start at \(x_0=\mathbf1\) and apply an arbitrary sequence of
generators, writing \(x_{r+1}=A_{\sigma_r}x_r\). Put
\(m_r=\mathbf1^\top x_r/d\) and \(z_r=x_r-m_r\mathbf1\).
All the means are positive. Let
\(y=\mathbf1+\alpha(e_i-e_j)\) be the common vector of row sums.
We claim that
\begin{equation}\label{eq:mean-control}
       \|z_r\|_\infty\le2\alpha m_r,\qquad
       \|x_{r+1}-m_r y\|_\infty\le\tfrac18\alpha m_r .
\end{equation}
The first inequality holds at \(r=0\). Given this inequality at
\(r\), we have
\[
 x_{r+1}-m_r y=(A_{\sigma_r}-J_d)z_r,\qquad
 \|A_{\sigma_r}-J_d\|_\infty\le 1/16 .
\]
This proves the second inequality. Since \(y\) has mean one,
\(|m_{r+1}-m_r|\le\alpha m_r/8\). In particular
\(7m_r/8\le m_{r+1}\le9m_r/8\). Subtracting the mean gives
\(\|z_{r+1}\|_\infty\le(1+1/8+1/8)\alpha m_r\le2\alpha m_{r+1}\),
closing the induction.

Now the column sums in \eqref{eq:margins} give the exact recursion
\begin{equation}\label{eq:mean-update}
          m_{r+1}=m_r+\frac{\alpha}{d}\bigl(x_r(k)-x_r(\ell)\bigr).
\end{equation}
If \(i=\ell\) or \(j=k\), then \(y_k-y_\ell\le-\alpha\).
For every \(r\ge1\), \eqref{eq:mean-control} gives
\[
          x_r(k)-x_r(\ell)\le -\tfrac34\alpha m_{r-1}
                              \le -\tfrac12\alpha m_r .
\]
Thus \(m_{r+1}\le(1-\alpha^2/(2d))m_r\) for \(r\ge1\).
The entries of \(x_r\) are the row sums of the product.
By \eqref{eq:mean-control} the largest is at most \(3m_r\).
This proves uniform exponential decay.

In the remaining overlap cases \(i=k\) or \(j=\ell\), so
\(y_k-y_\ell\ge\alpha\). The same error estimate gives
\(x_r(k)-x_r(\ell)\ge\alpha m_r/2\) for \(r\ge1\).
By \eqref{eq:mean-update} the mean never drops below one, and
strict stability fails.
\end{proof}

For the disjoint indices of Theorem~\ref{thm:line} the mean stays
exactly one through the first two steps. Indeed \(x_1=y\) and
\(y_k=y_\ell=1\). The subsequent evolution depends on the individual
entries of the matrices.

\subsection{Contracting lengths and gaps}

Fix the family \(\mathcal B(t)\) in the proof of Theorem~\ref{thm:line}.
For each positive dyadic \(t\le1\), the search for a length \(n\)
with \(M_n(\mathcal B(t))<1\) recognizes strict stability. Since
the joint spectral radius never exceeds one, equality to one is the
complementary problem. It is complete for complements of computably
enumerable sets. In particular, no algorithm recognizes exactly the
parameters for which equality holds.

For a positive dyadic \(t\le1\), let \(b(t)\) denote the combined bit
length of its reduced numerator and denominator. For example,
the parameter \(t_e=2^{-2sL}\) in \eqref{aff:address} has
\(b(t_e)=2sL+2\). We now ask how long the search for a contracting
length can take on stable inputs.

\begin{corollary}\label{cor:gap}
On the strictly stable dyadic instances of this one family, there is
no computable upper bound in terms of \(b(t)\) on the least \(n\)
such that \(M_n(\mathcal B(t))<1\). There is also no positive
rational-valued computable lower bound in terms of \(b(t)\) on
\(1-\jsr(\mathcal B(t))\).
\end{corollary}

\begin{proof}
Given the first bound, test all lengths up to that bound by rational
arithmetic. If none gives contraction, the instance cannot be stable.
This would decide strict stability, contradicting
Theorem~\ref{thm:line}.

Suppose a computable function \(g(b)>0\) gave the proposed lower
bound on the gap. Replacing \(g\) by \(\min\{g,1/2\}\), we may assume
\(g(b)\le1/2\). Compute the first positive \(n\) with
\(3(1-g(b))^n<1\). By \eqref{eq:finite-bound}, this length gives
contraction simultaneously for all stable inputs of size \(b\).
This contradicts the first assertion.
\end{proof}

Both conclusions hold for any undecidable strict stability problem
with the promise \(\jsr\le1\), where \(b\) is the input length.
For the second, a positive computable gap \(g(b)\) would let us
decide stability by approximating \(\jsr\) to within \(g(b)/3\)
and comparing with \(1-g(b)/2\).

\section{Lean formalization and reproducibility}\label{sec:lean}

The Lean proofs are available at
\begin{center}
\href{\leanrepo}{\nolinkurl{github.com/j49liu/strict-jsr-undecidability-lean}}
\end{center}
We checked \href{\leanrepo/tree/\leancommit}{commit \texttt{9ae8606}}
with Lean~4.35.0~\cite{Lean} and mathlib~v4.35.0~\cite{Mathlib}.
The proofs cover the paperfolding estimates, the simulation and the
reduction to two matrices.

\paragraph{Where to start.}
The linked declarations belong to the namespace \texttt{StrictStability}.
\begin{itemize}
\item \leanthm{Main}{20}{main\_reduction}
gives Theorem~\ref{thm:main}.
\item \leanthm{UniformOrder}{17}{uniform\_order\_lines} fixes the order before the tolerance
in Proposition~\ref{prop:one-order}. The theorem
\leanthm{Padding}{176}{eventual\_order\_lines} extends this result to all sufficiently
large orders.
\item The main result, \leanthm{Local}{65}{local\_lines},
gives Theorem~\ref{thm:line} and Corollary~\ref{cor:gap} on the same line.
\texttt{Margins.Prescribed} specifies the four indices and their sums.
The fields \texttt{noCutoff} and \texttt{noGap} of
\texttt{Affine.LineConclusions} give the corollary.
\item \leanthm{Substochastic}{39}{substochastic\_iff} gives the two-step test and
\leanthm{Overlap}{212}{overlap\_iff} gives Proposition~\ref{prop:overlap}.
\end{itemize}
The file \leanfile{Results.lean}{\texttt{Results.lean}} prints the statements
and their principal definitions. The \leanfile{README.md}{proof map}
links individual lemmas to the source files.

\paragraph{Scope of the proofs.}
Lean represents programs by \texttt{Nat.Partrec.Code}. For the
universal computation in Section~\ref{sec:line}, a fixed counter
program searches successive time bounds for a terminating evaluation.
The proof establishes existence of the rational data without printing
the final matrix order or the tables of entries.

Some auxiliary constructions differ in detail. In
Proposition~\ref{prop:clock}, \leanthm{FoldingDetector}{30}{Folding.clock\_family} uses one
Galois-invariant basis and a fixed rational rescaling of \(\lambda\).
This gives the detector for rational \(0<\lambda\le1\) without checking
numerical bounds for the particular basis in the appendix. The order \(27\,648\) is that of the detector alone.
Lean uses a Walsh basis in Lemma~\ref{aff:encoding}.

\medskip
\noindent\begin{minipage}{\linewidth}
\textbf{Checking the proofs.}\quad
With Elan installed, run these commands from the project root.
The \leanfile{lake-manifest.json}{manifest} pins all dependencies.
\begin{verbatim}
lake exe cache get
lake build
lake env lean -j2 -DwarningAsError=true Audit.lean
lake env leanchecker --fresh -v StrictStability
\end{verbatim}
\end{minipage}\par\smallskip\noindent
The \leanfile{Audit.lean}{audit} checked 4,801 declarations in 154 modules. The only axioms
used are \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. A fresh kernel replay including all dependencies
passed. The \leanfile{verification.txt}{verification record} includes the
output of these checks. Lean and the separate script
\leanfile{verify_folding.py}{\texttt{verify\_folding.py}} each
check all 510 coefficient comparisons in Appendix~\ref{sec:folding}.
The script uses only the Python standard library.

\medskip
\noindent\begin{minipage}{\linewidth}
\textbf{Use of AI and prior work.}\quad
The author used OpenAI's ChatGPT and Codex to obtain the results,
formalize the proofs in Lean and draft the manuscript. The author
has not yet reviewed the full argument.

\smallskip
The main proof combined Du's paperfolding argument~\cite{Du} with
a queue simulation. The Codex agent was also aware of Li's
counterexample to the rational finiteness conjecture~\cite{Li}. The
three preprints~\cite{Chen,LiFixed,Tanaka} proving undecidability of
strict stability, discussed in Section~\ref{sec:related}, were found
after the first draft was completed.
\end{minipage}\par

\appendix
\section{A rational realization of the paperfolding sequences}\label{sec:folding}

We prove Proposition~\ref{prop:clock}. On factors of \(X\), the norm
of the product must stay above a fixed positive constant. Along any
sequence of words in which the number of occurrences of a fixed
forbidden block tends to infinity, the norm must tend to zero.
Both requirements must hold even though every nonempty product is Schur.

The quantity that measures the loss along a word \(u\) will be
\(-\log\rho(A_u)\). We first work with a function \(F(s,u)\) of a
small parameter and a nonempty cyclic word. We prove that \(F\) is
strictly negative and that, for fixed \(s\), \(-F\) bounds up to
a constant the number of cuts and discarded letters needed to obtain
pieces with one alternating parity class. Removing that class
shortens each piece and squares the parameter. We then construct
positive rational matrices with
\(\log\rho(A_u(\lambda))=F(\lambda^2,u)\). Positivity lets us compare
the spectral radius with the norm, so we can pass from cyclic words
to ordinary factors of \(X\).

We adapt Du's folding identity, local expansion and induction on
words~\cite[Sections~2--7]{Du}. Our choice of tensor factors changes
the coefficient inequalities through degree eight and gives order
\(27\,648\) after rational descent. The last step of the proof uses
these estimates to count all occurrences of forbidden blocks, including
overlapping occurrences.

\subsection{Folding and the choice of factors}

Recall from~\eqref{eq:paperfolding} that the signs on the odd
arguments alternate. The signs on the even arguments form another
paperfolding sequence after division of the arguments by two.
To model the reverse operation on a word \(v=\delta_1 e_1\cdots
\delta_l e_l\) of even length, put
\[
 D(v)=(+\,\delta_1\, -\, e_1)\cdots(+\,\delta_l\, -\, e_l).
\]
In each block of four letters we wish to remove the fixed signs
\(+,-\) by one change of basis that works for all four choices of
\(\delta_i,e_i\).

For a pair \(M_+,M_-\) and a nonempty sign word \(u=u_1\cdots u_L\)
write \(M_u=M_{u_1}\cdots M_{u_L}\), with \(+\) and \(-\) denoting
\(1\) and \(-1\). For \(k\in\{1/2,1\}\), set \(\gamma=1-k\). For
complex \(z\) with \(|z|\le 1/100\), put
\[
 P=\frac{1+\sqrt{1-4\gamma^2z^2}}{2},\qquad
 p=\sqrt P,\qquad q=\frac{\gamma z}{p},\qquad a^2=kz .
\]
The square roots in \(P,p\) take the value one at zero. They are
holomorphic on a neighborhood of this disk, with \(|P-1|<0.001\).
Indeed, rationalizing \(1-\sqrt{1-4\gamma^2z^2}\) gives a denominator
of modulus at least one. Use either choice of \(a\) at each \(z\).
Define
\[
 B=\operatorname{diag}(p,q),\qquad
 J=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 M_{k,\sigma}(z)=B+\sigma aJ \quad(\sigma=\pm1).
\]
Changing the sign of \(a\) conjugates both matrices by
\(\operatorname{diag}(1,-1)\). We have \(p^2+q^2=1\), \(pq=\gamma z\)
and \(\det M_{k,\sigma}(z)=z\).

Let \(\mathcal P_r\) denote the set of primitive \(r\)-th roots of
unity. For \(0<s\le1/100\), define
\begin{equation}\label{fold:F}
 F(s,u)=\sum_{(k,m,r,h)} h\sum_{\omega\in\mathcal P_r}
             \log\rho\bigl(M_{k,u}(s^m\omega)\bigr),
\end{equation}
where the summation uses the six rows of the following array.
The last column counts factors with multiplicity.
\begin{equation}\label{fold:parameters}
 \begin{array}{ccccc}
 \toprule
 k&m&r&h&h|\mathcal P_r|\\
 \midrule
 1/2&1&3&2&4\\
 1&1&1&1&1\\
 1&1&9&1&6\\
 1&3&1&2&2\\
 1&5&1&1&1\\
 1&7&3&1&2\\
 \bottomrule
 \end{array}
\end{equation}
The factors are invertible, so cyclically shifting \(u\) conjugates
each product and leaves \(F\) unchanged. The powers \(s^3,s^5,s^7\)
in the last three rows let us adjust the higher coefficients of
\(F\) without changing its first two coefficients. All rows obey
the same folding identity because \((s^m)^2=(s^2)^m\) and squaring
permutes the primitive roots of each of the three orders.

\begin{lemma}\label{fold:identity}
For every nonempty even word \(v\) and \(0<s\le1/100\),
\begin{equation}\label{fold:squaring}
             F(s,D(v))=F(s^2,v).
\end{equation}
\end{lemma}

\begin{proof}
We give the calculation of Du~\cite[Lemma~3]{Du}. Fix \(k,z\) with
\(0<|z|\le1/100\), suppress these parameters, and denote evaluation
at \(z^2\) by a prime. Put \(V=M_+ B M_+^\top\), using the ordinary
transpose over \(\mathbb C\). Since \(M_-=M_+^\top\)
and \(YJY^\top=(\det Y)J\) in dimension two, we have
\[
 M_+M_\delta M_-=V+\delta azJ,\qquad
 \operatorname{tr}(VB)=p^4+q^4+2kzpq=1,\qquad
 \det(VB)=\gamma^2z^4 .
\]
The trace equality uses \(\gamma(k-\gamma)=0\). Hence the distinct
eigenvalues of \(VB\) are \((p')^2,(q')^2\).

We construct a matrix \(C\) satisfying
\[
 C^\top B C=B',\qquad C^{-1}V C^{-\top}=B',\qquad \det C=a'/a.
\]
If \(\gamma\ne0\), the matrix \(VB\) is self-adjoint for the
nondegenerate symmetric bilinear form with matrix \(B\). Its two
eigenvectors are orthogonal for this form. Neither has zero square,
since it would then be orthogonal to a basis. Take these vectors in
eigenvalue order as columns of \(C\), scaling them over \(\mathbb C\)
to have squares \(p',q'\). The second identity follows from
\(C^{-1}VB C=(B')^2\). Taking determinants in the first gives
\((\det C)^2=z=(a'/a)^2\), so a column sign gives the third.
If \(\gamma=0\), all three identities hold for
\(C=\left(\begin{smallmatrix}1&0\\ a&a'/a\end{smallmatrix}\right)\).
Consequently
\[
 C^{-1}M_+M_\delta M_-M_e C
 =\left(B'+\frac{\delta az}{\det C}J\right)
    \bigl(B'+ea(\det C)J\bigr)=M'_\delta M'_e .
\]
The matrix \(C\) is the same for all blocks. Thus the whole product
for \(D(v)\) at \(z\) is similar to the product for \(v\) at \(z^2\).
Taking log spectral radii and summing over the roots in each row
proves~\eqref{fold:squaring}.
\end{proof}

\subsection{A local series for the log spectral radius}

We need to know how much a cut in \(u\) changes each Taylor
coefficient of \(F\). Following Du~\cite[Section~4]{Du}, we track
a line through the product and add the logarithms of the scale
factors. The coefficient of degree \(j\) at each step will depend
on at most \(j+1\) letters. Only windows near a cut can change.

Read the indices of \(u\) cyclically and write \(x_i=u_i u_{i+1}\).
For one factor set \(t=z/P\). We seek vectors
\(v_i=(1,u_i(a/p)R_i)^\top\) such that \(M_{k,u_i}(z)v_{i+1}\)
is a multiple of \(v_i\). This leads to the cyclic system
\begin{equation}\label{fold:recursion}
      R_i=1+\frac{t x_i R_{i+1}}{1-kt x_i R_{i+1}}.
\end{equation}
On \(\max_i|R_i|\le2\) the right-hand side has modulus less than
two, since \(|t|<0.011\). Its derivative in \(R_{i+1}\) has modulus
at most \(0.011/(1-0.022)^2<0.012\). Simultaneous iteration from
all ones gives the unique solution there, holomorphic on the open
disk and continuous on the closed disk by uniform convergence.
For this solution, direct multiplication gives
\[
 M_{k,u_i}(z)v_{i+1}=p(1-kt x_i R_{i+1})v_i .
\]
Each scalar has modulus greater than \(0.9\). Since \(v_{L+1}=v_1\),
their product is an eigenvalue of \(M_{k,u}(z)\). The determinant
\(z^L\) bounds the modulus of the other eigenvalue by
\((|z|/0.9)^L\). We obtain
\[
 \log\rho(M_{k,u}(z))=\Re\sum_{i=1}^L H_i(z),\qquad
 H_i(z)=\tfrac12\log P+\log(1-kt x_i R_{i+1}).
\]
The logarithms vanish at zero and \(|H_i|<1\) on the disk, by
the power series for \(\log(1+w)\).

For \(j\ge1\), the coefficient of \(z^j\) in \(H_i\) depends only
on \(x_i,\ldots,x_{i+j-1}\). Indeed, replace \(R_{i+j}\) by one
and substitute backwards using~\eqref{fold:recursion}. The initial
error is \(O(z)\). Each of the \(j-1\) substitutions and the last
logarithm increases the order of this error by at least one. This
reasoning also applies when a window wraps around a short word.
Denote the coefficient by \(h_{k,j}(x_i,\ldots,x_{i+j-1})\).
The finite substitutions use only series with rational coefficients.
Hence \(h_{k,j}\) is rational, and Cauchy's estimate on the circle
of radius \(1/100\) bounds its modulus by \(100^j\).

Write \(c_r(j)=\sum_{\omega\in\mathcal P_r}\omega^j\). Subtracting
the sum over all \((r/3)\)-rd roots from that over all \(r\)-th roots
gives
\[
 c_1(j)=1,\qquad
 c_r(j)=r\,\mathbf1_{\{r\mid j\}}-(r/3)\,\mathbf1_{\{(r/3)\mid j\}}
 \quad(r=3,9).
\]
In particular these sums are real. For \(0<s<1/100\), formula
\eqref{fold:F} becomes
\begin{align}
 F(s,u)&=\sum_{j\ge1} f_j(u)s^j,\qquad
 f_j(u)=\sum_{i=1}^L \psi_j(x_i,\ldots,x_{i+j-1}),\label{fold:series}\\
 \psi_j(x_1,\ldots,x_j)&=
 \sum_{\substack{(k,m,r,h)\\m\mid j}}
 h\,c_r(j/m)\,h_{k,j/m}(x_1,\ldots,x_{j/m}),
 \qquad |\psi_j|\le16\cdot100^j.\label{fold:local}
\end{align}
The bound uses the last column of~\eqref{fold:parameters}.
In particular \(F(s,u)\) tends to zero with \(s\) for every fixed word.
For an example of the cancellation between rows, the linear
coefficient in one factor is \(h_{k,1}(x_1)=-kx_1\). The first
three rows contribute \(x_1,-x_1,0\) to \(\psi_1\), respectively,
and the other rows start at degree three or higher.

\subsection{A finite verification through degree eight}

We now relate the low-order coefficients to the positions where
alternation fails. If \(u=D(v)\), the relation \(u_{i+2}=-u_i\)
holds on one parity class. Two failures at an odd distance force
failures on both classes. To count nearby failures we use Du's
defect counts~\cite[Sections~5--6]{Du}. Put
\[
 d_i=\mathbf1_{\{u_i=u_{i+2}\}}=\mathbf1_{\{x_i=x_{i+1}\}},\qquad
 N_\ell(u)=\sum_{i=1}^L d_i d_{i+\ell}\quad(\ell=1,3,5).
\]
Let \(N_0(u)\) and \(N_a(u)\) count starts of \(000000\) and \(101010\),
respectively, in the cyclic string of bits \(d_i\). All counts include
overlaps. Write
\[
 B_*(u)=N_1(u)+N_3(u)+N_5(u)+N_0(u)+N_a(u).
\]
The two six-bit patterns will also control defects that appear
after we remove the alternating signs.

\begin{lemma}\label{fold:certificate}
For every nonempty cyclic word the coefficients in~\eqref{fold:series}
satisfy
\begin{equation}\label{fold:bounds}
\begin{aligned}
 f_1=f_2=f_3&=0,                     & f_4&=-4N_1,\\
 f_5&\le128N_1,                      & f_6&\le128N_1-8N_3,\\
 f_7&\le128(N_1+N_3),                & f_8&\le128(N_1+N_3)-N_5-N_0-N_a .
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
The bounds concern sums over cyclic words. A term in a single window
may exceed its proposed bound. For instance, \eqref{fold:local}
gives \(\psi_3(x_1,x_2,x_3)=x_2-x_1\). The sum vanishes because
each \(x_i\) appears once with each sign. We check the higher
degrees by allowing a similar difference to telescope.

For \(1\le j\le8\) take all \(2^j\) sign strings
\(x=(x_1,\ldots,x_j)\). Let \(T_j(x)\) be the right-hand side
of the degree \(j\) bound in~\eqref{fold:bounds}, with each count
replaced by its contribution at the first position. For instance,
\(T_6=128d_1d_2-8d_1d_4\), where \(d_i=\mathbf1_{\{x_i=x_{i+1}\}}\).
All needed bits occur in the string without wrapping.

Use \(x\) as an edge from its length-\((j-1)\) prefix \(a_x\) to
its length-\((j-1)\) suffix \(b_x\). We verify that a rational
potential \(g_j\) on the vertices satisfies
\begin{equation}\label{fold:potential}
 w_x=\psi_j(x)-T_j(x)\le g_j(b_x)-g_j(a_x)
\end{equation}
on every edge, with equality for \(j\le4\). Consecutive windows
overlap in \(j-1\) signs, so they trace a closed walk in this graph
even when the word is shorter than \(j\). Summing along the walk
eliminates \(g_j\) and yields~\eqref{fold:bounds}.

Here are all the steps of the finite check. In computing
\(\psi_j\) from~\eqref{fold:local}, use the ring \(\Q[z]/(z^9)\).
For each \(k\), start with \(P=1\) and repeat
\(P\gets1-\gamma^2z^2/P\) four times. This is sufficient because
the true \(P\) satisfies this fixed point equation and each step
increases the order of the error by two. Put \(t=z/P\). For a
string \(y_1,\ldots,y_l\) of length \(l=j/m\) in a term
of~\eqref{fold:local}, compute \(h_{k,l}\) as follows.
\[
\begin{array}{ll}
 &R\gets1\\
 \text{for }i=l,l-1,\ldots,1
     &H\gets t y_i R,\quad U\gets1-kH,\quad R\gets1+H/U\\
 \text{return}
     &[z^l]\bigl(\tfrac12\log P+\log U\bigr).
\end{array}
\]
These operations use~\eqref{fold:recursion} with terminal value one.
For \(U_0=1\), the coefficients \(L_i\) of \(\log U\) are given by
\(L_0=0\) and
\[
 L_i=U_i-\sum_{a=1}^{i-1}(a/i)L_a U_{i-a},
\]
as follows from \(U(\log U)'=U'\).

For each \(j\), traverse the edges in lexicographic order with
\(+1\) before \(-1\). Use each new potential value immediately.
\[
\begin{array}{ll}
 \text{for every vertex }v&g_j(v)\gets0\\
 \text{repeat }2^{j-1}-1\text{ times}
      &\text{for every edge }x\text{ set }
        g_j(b_x)\gets\max\{g_j(b_x),g_j(a_x)+w_x\}\\
 \text{for every edge }x
      &\text{check }w_x\le g_j(b_x)-g_j(a_x)
           \text{ and equality if }j\le4 .
\end{array}
\]
The last pass only tests the values. Thus no convergence assertion
about the updates is needed. The exact rational comparisons give
\[
 \begin{array}{lrrrrrrrr}
 \toprule
 j&1&2&3&4&5&6&7&8\\
 \midrule
 \text{Edges checked}&2&4&8&16&32&64&128&256\\
 \max g_j&0&0&2&1&33/4&29/2&609/8&2175/8\\
 \text{Failed comparisons}&0&0&0&0&0&0&0&0\\
 \bottomrule
 \end{array}
\]
This verifies~\eqref{fold:potential} on all \(510\) strings.
\end{proof}

The script \leanfile{verify_folding.py}{\texttt{verify\_folding.py}} reproduces the table
using rational arithmetic. The Lean proof checks the inequalities
independently by clearing denominators.

\subsection{Cutting a cyclic word}

The bound in~\eqref{fold:local} gives a Taylor remainder of order
\(|u|s^9\). For fixed \(s>0\) this estimate grows with the word
length even when \(B_*(u)\) stays bounded. It then gives no control
over the sign of \(F(s,u)\). Du's cutting argument%
~\cite[Lemmas~7--8]{Du} replaces the dependence on \(|u|\) by a
dependence on \(B_*(u)\) and remainders for shorter words.

\begin{lemma}\label{fold:cut}
If \(B_*(u)=0\), a cyclic shift of \(u\) is \(D(v)\) for a
nonempty even word \(v\). If \(B_*(u)>0\), we can retain disjoint
consecutive pieces \(u_i=D(v_i)\) of the cyclic word, possibly
none, with each \(v_i\) nonempty and even, such that
\begin{equation}\label{fold:pieces}
 \#\{i\}\le B_*(u),\qquad
 |u|-\sum_i|u_i|\le8B_*(u),\qquad
 \sum_i N_1(v_i)\le5B_*(u).
\end{equation}
Each \(N_1(v_i)\) refers to the cyclic word \(v_i\) alone.
\end{lemma}

\begin{proof}
The cuts will separate the places where the ones in \(d\) change
parity. If all bits vanish we may discard the whole word, since
\(N_0=|u|\). Otherwise, from each one measure the forward distance
to the next one, returning to the same site after \(|u|\) steps if
it is the only one. Each odd distance accounts for a distinct
contribution to \(B_*\). Distances \(1,3,5\) contribute at their
starting sites to \(N_1,N_3,N_5\), respectively. For a larger odd
distance, the six positions after the starting site are all zero,
giving a contribution to \(N_0\).

If all distances are even then \(|u|\) is even and all ones have the
same parity. On the other parity the letters of \(u\) alternate
cyclically, since \(d_i=0\) implies \(u_{i+2}=-u_i\). Thus \(|u|\)
is a multiple of four and starting at a plus on the alternating
parity gives \(D(v)\). This proves the assertion for \(B_*=0\).
For \(B_*>0\) we retain this whole piece if all distances are even.

If some distances are odd, cut \(u\) before each site reached by
an odd distance.
We obtain at most \(B_*\) intervals. Starting from the first site
of each interval, all further ones lie at even offsets. The letters
at odd offsets therefore alternate. If the interval has at least
four letters, either offset one or offset three carries a plus.
Start at that plus and take the longest multiple of four letters
available. This discards at most three letters from each end.
An interval shorter than four is discarded entirely. The nonempty
pieces have the form \(D(v_i)\) and satisfy the first two bounds
in~\eqref{fold:pieces}.

It remains to count the defects of the shorter words.
Each start counted by \(N_1(v_i)\) gives four successive letters
\(\alpha\beta\alpha\beta\). Exclude the last four possible starts
in each \(v_i\), or all starts if it is shorter. At every remaining
start the four letters and at least one further letter fit without
wrapping. Thus the corresponding eight letters in \(u_i\) are
\[
       \alpha,\ \tau,\ \beta,\ -\tau,\ \alpha,\ \tau,\ \beta,\ -\tau
       \qquad(\tau=\pm1).
\]
The six bits starting there are \(101010\) if \(\alpha=\beta\)
and \(000000\) otherwise. Distinct starts remain distinct in \(u\).
Hence \(\sum_i N_1(v_i)\le N_a+N_0+4B_*\le5B_*\), including when
we retained a single whole piece.
\end{proof}

\subsection{The loss in every finite product}

We use the pieces twice. In the Taylor remainder, only windows
near the cuts or discarded letters need a new estimate. On each
retained piece the folding identity lets us apply induction at
the smaller parameter \(s^2\). We follow Du~\cite[Proposition~9]{Du}
with the coefficients of Lemma~\ref{fold:certificate}.

\begin{lemma}\label{fold:strict}
For every nonempty word \(u\) and \(0<s\le10^{-40}\),
\begin{equation}\label{fold:loss}
 F(s,u)<0,\qquad -F(s,u)\ge\tfrac12s^8B_*(u).
\end{equation}
\end{lemma}

\begin{proof}
Write \(R_l(s,u)=F(s,u)-\sum_{j=1}^l f_j(u)s^j\). Suppose first
that \(B_*=B_*(u)>0\), and take the pieces of
Lemma~\ref{fold:cut}. We claim that
\begin{equation}\label{fold:remainder}
 \left|R_8(s,u)-\sum_i R_4(s^2,v_i)\right|\le10^{21}B_*s^9 .
\end{equation}
By~\eqref{fold:squaring}, the terms through degree eight for
\(D(v_i)\) are precisely the terms through degree four for \(v_i\)
evaluated at \(s^2\). Thus
\(R_8(s,u_i)=R_4(s^2,v_i)\). At degree \(j\) each discarded start
costs at most \(16\cdot100^j\) by~\eqref{fold:local}. In each
piece at most \(j\) starts can have a different window, since \(j\)
successive \(x\)'s use \(j+1\) letters. Count both the old and the new
values at those starts. By~\eqref{fold:pieces}, the discrepancy at
degree \(j\) is at most \(16(8+2j)100^j B_*\). For \(q_0=100s<0.01\),
summing over \(j\ge9\) gives the bound
\[
 16B_*q_0^9\left(\frac{26}{1-q_0}+\frac{2q_0}{(1-q_0)^2}\right)
           <10^{21}B_*s^9,
\]
which proves~\eqref{fold:remainder}.

To use~\eqref{fold:remainder}, we need an upper bound on
\(R_4(s^2,v_i)\). This is why we prove~\eqref{fold:loss}
simultaneously with
\begin{equation}\label{fold:induct}
             F(s,u)\le(-4+256s)s^4N_1(u)
\end{equation}
by induction on \(|u|\), for all \(s\) in the stated range. If
\(B_*=0\), use Lemma~\ref{fold:cut} and~\eqref{fold:squaring} to
replace \(u\) by a shorter word at \(s^2\). Strict negativity for
that word suffices since \(N_1(u)=0\).

For \(B_*>0\), apply~\eqref{fold:induct} to each shorter \(v_i\)
at \(s^2\). By~\eqref{fold:bounds} the result is
\[
 R_4(s^2,v_i)=F(s^2,v_i)+4s^8N_1(v_i)\le256s^{10}N_1(v_i).
\]
An empty list needs no induction hypothesis, in particular at
length one. Combining~\eqref{fold:bounds}, \eqref{fold:pieces}
and~\eqref{fold:remainder} yields
\[
\begin{aligned}
 F(s,u)\le{}&
    -4s^4 N_1-8s^6 N_3-s^8(N_5+N_0+N_a)\\
 &+128(s^5+s^6+s^7+s^8)N_1+128(s^7+s^8)N_3\\
 &+(10^{21}s^9+1280s^{10})B_*\\
 \le{}&(-4+256s)s^4N_1-7s^6N_3-\tfrac12s^8(N_5+N_0+N_a).
\end{aligned}
\]
For the last inequality the coefficient of \(B_*\) in the preceding
line is less than \(s^8/2\) for \(s\le10^{-40}\). At least one
count is positive. This proves both assertions.
\end{proof}

\subsection{A simultaneous rational form}

We now turn the sum of logarithms in~\eqref{fold:F} into the
logarithm of a single spectral radius. A tensor product multiplies
the spectral radii of the factors, but the entries of the original
factors involve both radicals and roots of unity. We eliminate
these in two steps, adapting Du~\cite[Section~8]{Du}.

Set \(s=\lambda^2\), where \(0<\lambda\le10^{-20}\), and put
\(K=\Q(\zeta)\) with \(\zeta=\exp(2\pi i/9)\).
First we obtain matrices over \(K[\lambda]\) with the prescribed
spectral radii. Then we give a common change of basis over \(K\)
that makes all coefficients rational.

\paragraph{Simple factors and symmetric squares.}
For each row of~\eqref{fold:parameters} and each
\(\omega\in\mathcal P_r\), take \(z=\lambda^{2m}\omega\). All
multiplicity-one factors have \(k=1\), so we use
\[
      \begin{pmatrix}
          1&-\sigma\lambda^m\omega^5\\
          \sigma\lambda^m\omega^5&0
      \end{pmatrix}.
\]
Indeed \(p=1,\ q=0\) and \((\omega^5)^2=\omega\).
There are ten such factors. The remaining two rows of
\eqref{fold:parameters} have multiplicity two and give three
choices of \((k,m,\omega)\). For each choice use the action
of \(M=M_{k,\sigma}(z)\) on
symmetric matrices by \(Y\mapsto MYM^\top\). Products act by
the same formula. By triangularization a product with eigenvalues
\(\alpha,\beta\) acts with eigenvalues
\(\alpha^2,\alpha\beta,\beta^2\). Thus the spectral radius of the
action is the square required by the multiplicity. This realizes
the two copies in dimension three.

Following Du~\cite[Section~8.1]{Du}, set
\(r_0=(p+q)/2\) and \(t_0=(p-q)/2\). Use the basis
\[
 I,\qquad r_0 t_0\operatorname{diag}(1,-1),\qquad
 \frac{a t_0}{\lambda}\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
It is common to both signs, with \(a\ne0\) and \(p\ne\pm q\).
Applying \(Y\mapsto MYM^\top\) to the basis elements gives the
columns of
\[
 U_\sigma=
 \begin{pmatrix}
 r_0^2+t_0^2+a^2&2r_0^2t_0^2&-2\sigma a^2t_0^2/\lambda\\
 2&r_0^2+t_0^2-a^2&-2\sigma a^2/\lambda\\
 2\sigma\lambda&2\sigma r_0^2\lambda&pq-a^2
 \end{pmatrix}.
\]
Since \(r_0^2=(1+2\gamma z)/4\), \(t_0^2=(1-2\gamma z)/4\),
\(pq=\gamma z\) and \(a^2=kz\), every entry belongs to
\(K[\lambda]\), including those with \(a^2/\lambda\).
Use the three-dimensional factor \(S_0^{-1}U_\sigma S_0\), where
\[
 S_0=\begin{pmatrix}1&1&0\\4&-4&0\\0&0&1\end{pmatrix},\qquad
 U_\sigma(0)=
 \begin{pmatrix}1/2&1/8&0\\2&1/2&0\\0&0&0\end{pmatrix}
 =S_0 E_{11} S_0^{-1}.
\]

Let \(V_\sigma\) be the tensor product of these thirteen factors
in the row order of~\eqref{fold:parameters}, with the roots in
each row ordered by increasing exponent of \(\zeta\) from zero
through eight. The order is \(d=2^{10}3^3=27\,648\). Every
factor has constant term \(E_{11}\) in its own dimension, so
\(V_\sigma(0)=E_{11}\). The tensor product formula for eigenvalues
gives
\begin{equation}\label{fold:realization}
                 \log\rho(V_u(\lambda))=F(\lambda^2,u).
\end{equation}

We will make the entries positive by conjugating the common
constant term to the averaging projection. To control the error
after the changes of basis, we record an explicit bound in
maximum absolute row sum norm.
The difference of a simple factor from its constant term has
norm at most \(\lambda\). For the other factors,
\(|a^2|\le\lambda^2\), \(|r_0^2|,|t_0^2|\le1/2\) and
\(2r_0^2t_0^2-1/8=-\gamma^2z^2/2\). The displayed entries give
\(\|U_\sigma-U_\sigma(0)\|_\infty\le8\lambda\).
Conjugation costs a factor at most
\(\|S_0\|_\infty\|S_0^{-1}\|_\infty=8\).
Expanding the tensor product around its constant term and using
multiplicativity of the norm gives
\begin{equation}\label{fold:perturbation}
 \|V_\sigma(\lambda)-E_{11}\|_\infty
       \le(1+64\lambda)^{13}-1\le1664\lambda.
\end{equation}

\paragraph{Rational descent.}
The key point is that a field automorphism merely relabels the
factors in each row. We will choose basis vectors that are fixed
when we apply the automorphism to their entries and relabel their
coordinates at the same time.

The cyclic group \(G=\operatorname{Gal}(K/\Q)\) of order six
acts on \(\zeta\) by the powers prime to nine. Its permutations
of the roots in each row permute the tensor factors, hence also
the tensor coordinate indices. On vectors define
\(g(c e_i)=g(c)e_{g i}\) and extend additively. The formulas for
the factors show that every coefficient matrix of \(V_\sigma\)
commutes with this action.

For each orbit choose its least index \(i\) in lexicographic
order, with stabilizer \(H\). A fixed vector supported on this
orbit has coefficient \(\beta\) at \(i\) and coefficient
\(g(\beta)\) at \(gi\). This prescription is consistent exactly
when \(\beta\) belongs to the fixed field \(K^H\).
Write \(l=[G:H]\). Use the
following basis \(\beta_1,\ldots,\beta_l\) of \(K^H\) over \(\Q\).
\[
 \begin{array}{cl}
 \toprule
 l&\text{Basis}\\
 \midrule
 1&1\\
 2&1,\ \zeta^3\\
 3&1,\ \zeta+\zeta^{-1},\ \zeta^2+\zeta^{-2}\\
 6&1,\ \zeta,\ \ldots,\ \zeta^5\\
 \bottomrule
 \end{array}
\]
Indeed \(\zeta^3\) has degree two, and \(\zeta+\zeta^{-1}\)
generates a real field of index two in \(K\), since \(\zeta\)
is nonreal and quadratic over that field. The third element of
the cubic basis is the square of the second minus two.
Cyclicity gives uniqueness of the intermediate field of each
degree.

Form \(S\) from the columns
\[
        \sum_{gH\in G/H}g(\beta_j)e_{gi},
                 \qquad 1\le j\le l ,
\]
ordered first by the representatives \(i\), then by \(j\).
Each column is fixed by the action on vectors. Within each orbit
these columns give the matrix of embeddings of the basis.
The blocks are Vandermonde matrices on distinct conjugates, up
to adding twice the first column to the third in the cubic block.
Thus \(S\) is invertible. The entries are algebraic integers of
modulus at most two. The square of each block determinant is
fixed by \(G\), which permutes the rows. It is a nonzero rational
algebraic integer, so the determinant has modulus at least one.
The cofactor formula now gives
\[
          \|S\|_\infty\le12,\qquad
          \|S^{-1}\|_\infty\le6!\,2^5=23040 .
\]
A vector over \(K\) fixed by the action has rational coordinates
in this basis, by uniqueness of its expansion. Each coefficient
matrix preserves the fixed vectors. Hence
\[
         Q_\sigma(\lambda)=S^{-1}V_\sigma(\lambda)S
                  \in\Q[\lambda]^{d\times d}.
\]
The all-first tensor index forms the first singleton orbit,
so \(Q_\sigma(0)=E_{11}\).

\subsection{Positivity and bounded products}

One last change of basis gives strict positivity and a comparison
between norm and spectral radius that is uniform in the word length.
Let \(T\) have first column \(\mathbf1\) and remaining columns
\(e_j-e_1\), \(2\le j\le d\). The first coordinate of \(T^{-1}x\)
is the mean of the coordinates of \(x\), and the others are
\(x_j\) minus that mean. Thus \(\|T\|_\infty=d\),
\(\|T^{-1}\|_\infty\le2\) and \(T E_{11}T^{-1}=\mathbf1\mathbf1^\top/d\).
Define
\begin{equation}\label{fold:A}
                   A_\sigma(\lambda)=T Q_\sigma(\lambda) T^{-1}.
\end{equation}
The formulas use only rational operations in the fixed number field
\(K\), with \(\zeta^6+\zeta^3+1=0\), so the matrices are computable
and rational at rational \(\lambda\). By~\eqref{fold:perturbation}
and the bounds on the two changes of basis,
\[
 d\,\|A_\sigma(\lambda)-\mathbf1\mathbf1^\top/d\|_\infty
       \le \kappa\lambda<0.008,\qquad
 \kappa=2d^2\cdot23040\cdot12\cdot1664 .
\]
In particular every entry lies between
\((1-\kappa\lambda)/d\) and \((1+\kappa\lambda)/d\).
This proves strict positivity on the full parameter interval.

By~\eqref{fold:realization} and Lemma~\ref{fold:strict}, every
nonempty product has \(\log\rho(A_u(\lambda))=F(\lambda^2,u)<0\).
Write \(u=\sigma v\) and \(y=A_v(\lambda)\mathbf1\), where an
empty product is the identity. Every row sum of \(A_u(\lambda)\)
is an entry of \(A_\sigma(\lambda)y\), so it lies between
\((1-\kappa\lambda)\sum_j y_j/d\) and
\((1+\kappa\lambda)\sum_j y_j/d\). Thus the ratio of the largest
to the smallest row sum is at most
\[
 \frac{1+\kappa\lambda}{1-\kappa\lambda}\le e^{C\lambda},
                       \qquad C=3\kappa .
\]
Here \(\log((1+x)/(1-x))\le3x\) for \(0\le x\le0.008\).
The smallest row sum is at most the spectral radius, by iterating
the lower bound on \(\mathbf1\).
Thus with \(s=\lambda^2\) we have
\begin{equation}\label{fold:norm}
 e^{F(s,u)}\le\|A_u(\lambda)\|_\infty
        \le e^{C\lambda+F(s,u)}\le e^{C\lambda}.
\end{equation}
The inequalities also hold for the empty word with \(F(s,\varnothing)=0\).
This proves the first assertion of Proposition~\ref{prop:clock}.

\subsection{Which words have large products?}

So far we have worked with cyclic words, since the spectral radius
is invariant under cyclic shifts. We now need estimates for ordinary
words. We first show that every factor of \(X\) has bounded loss.
We then show that bounded loss restricts the number of forbidden
blocks. The two arguments use opposite directions of the recursive
description of \(X\).

In~\eqref{eq:paperfolding}, the signs on the odd arguments alternate.
On the even arguments, division by two gives a sequence in \(X\)
with the first directive sign removed. Conversely, take any
\(y(j)=f_b(\xi+j)\) in \(X\) and place \(y(j)\) at sites \(2j+a\)
for \(a\in\{0,1\}\). Fill the opposite parity with alternating
signs of either orientation. The result belongs to \(X\), with
phase \(2\xi-a\) and one new directive sign preceding \(b\).
Indeed the arguments at sites \(2j+a\) are \(2(\xi+j)\), and
the new directive sign fixes the orientation on the other parity.
A possible exceptional sign is inherited from \(y\).

\paragraph{Lower bound on all factors.}
Let \(w\) be a nonempty factor of \(X\). In a sequence containing
\(w\), extend it by at most three letters at each end to a word
\(D(v)\). Start on the last plus of the alternating parity at
or before the first site of \(w\), and stop just before the first
such plus strictly after the last site of \(w\). The extended word
has length a multiple of four. By the recursive description, \(v\)
is an even factor of \(X\) with \(|v|\le |w|/2+3\). Applying
\eqref{fold:norm} to \(w\) and the two end pieces gives
\[
 e^{F(s^2,v)}=e^{F(s,D(v))}
      \le\|A_{D(v)}(\lambda)\|_\infty\le e^{3C\lambda+F(s,w)} .
\]
Thus \(F(s,w)\ge F(s^2,v)-3C\lambda\). Iterate this construction,
squaring \(\lambda\) at each step. The lengths after \(j\) steps are at most
\(2^{-j}|w|+6\), so for fixed \(w\) the remaining log spectral radius
tends to zero by~\eqref{fold:series}. Hence
\[
 F(\lambda^2,w)\ge-3C\sum_{j\ge0}\lambda^{2^j}.
\]
The sum is finite and independent of \(w\). By~\eqref{fold:norm}
this proves the second assertion.

\paragraph{Upper bound on the number of forbidden factors.}
For a nonempty word \(u\), let \(P_l(u)\) count the starts of
length-\(l\) words wholly inside \(u\) that are not factors of \(X\).
These are ordinary linear windows. Write \(L_s(u)=-F(s,u)\).
We prove the stronger estimate
\begin{equation}\label{fold:forbidden}
                 P_l(u)\le C_l(s)\bigl(1+L_s(u)\bigr)
\end{equation}
for a constant \(C_l(s)\) depending only on \(l\) and
\(0<s\le10^{-40}\).

The induction here is on the length \(l\) of the forbidden block.
The word \(u\) containing the block may have arbitrary length.
We prove the estimate simultaneously for all \(0<s\le10^{-40}\),
writing \(\lambda=\sqrt{s}\).
Both single signs occur in \(X\), so \(C_1(s)=0\) suffices.
For \(l\ge2\), apply Lemma~\ref{fold:cut} to \(u\), retaining a
single rotated piece if \(B_*(u)=0\). Regard each discarded letter
as a separate piece. Write \(p\) for the number of retained pieces
\(D(v_i)\), \(q\) for the number of discarded letters and \(b=p+q\).
By~\eqref{fold:pieces} and~\eqref{fold:loss},
\begin{equation}\label{fold:count}
       b\le1+9B_*(u)\le1+18s^{-8} L_s(u).
\end{equation}
Rotate \(u\) to a piece boundary. Cyclic invariance of \(F\),
submultiplicativity and~\eqref{fold:norm} give
\[
 e^{-L_s(u)}
    \le \exp\left(C\lambda b-\sum_{i=1}^p L_{s^2}(v_i)\right),
 \qquad\text{so}\qquad
 \sum_{i=1}^p L_{s^2}(v_i)\le L_s(u)+C\lambda b .
\]
Here we used~\eqref{fold:squaring} on the retained pieces.

At most \(lb\) linear windows of length \(l\) meet a discarded
letter or cross a piece boundary. Indeed, starts at discarded
letters and the last \(l-1\) starts of each piece cover all these
windows, also when a piece crosses the original endpoints.
A window inside \(D(v_i)\) contains a consecutive word from \(v_i\)
of length \(l_-=\lfloor l/2\rfloor\) or \(l_+=\lceil l/2\rceil\),
according to its starting parity. If this shorter word is a
factor of \(X\), the converse construction above inserts the
alternating parity in the required orientation. The full window
is then a factor of \(X\). For each starting parity, the start
in \(v_i\) determines the start in \(D(v_i)\). Therefore
\[
 P_l(u)\le lb+\sum_{i=1}^p\bigl(P_{l_-}(v_i)+P_{l_+}(v_i)\bigr).
\]
Both lengths are strictly smaller than \(l\). The induction
hypothesis bounds the sum by
\[
 \bigl(C_{l_-}(s^2)+C_{l_+}(s^2)\bigr)
                   \bigl(p+L_s(u)+C\lambda b\bigr).
\]
Inserting~\eqref{fold:count} proves~\eqref{fold:forbidden}.

Finally, if \(\|A_u(\lambda)\|_\infty\ge\delta>0\), then
\eqref{fold:norm} gives \(L_s(u)\le C\lambda-\log\delta\).
Substituting this bound in~\eqref{fold:forbidden} gives the
required bound on \(P_l(u)\), independent of \(|u|\).
This proves the third assertion of Proposition~\ref{prop:clock}.

\end{document}